\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\newcommand{\ER}{\exists\mathbb R}
\newcommand{\brank}{\underline R}
\newcommand{\sbrank}{\underline R_{\mathrm{sym}}}
\newcommand{\cost}{b_{\mathbb R}}
\title{\bfseries\color{ink}Real Border Rank Is $\ER$-Complete for Symmetric 0--1 Cubic Tensors}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Real Border Rank Is ETR-Complete for Symmetric 0-1 Cubic Tensors},pdfsubject={Euclidean border rank, diagonal completion and real feasibility}}
\begin{document}
\maketitle
\begin{abstract}
Deciding whether a symmetric three-way array of zeros and ones has real Euclidean border rank at most a given integer is complete for the existential theory of the reals. The same holds when every approximating summand must be a symmetric cube. Both hardness results persist for smooth projective cubics with every diagonal entry one and only linearly many nonzero tensor entries.

For a simple graph with adjacency matrix $A$ on $n$ vertices, both real border ranks of
$\sum_i x_i^3+3z\,x^{\mathsf T}Ax+3z^2w$
equal $n+2$ plus the minimum cost of deleting vertices at unit price and completing the remaining diagonal at a price equal to the resulting matrix rank. On the reduction family the two possible values are consecutive integers. Deciding the parity of either rank is complete for polynomial time with parallel queries to real feasibility. The graph threshold problem is $\ER$-complete even for 2-connected, 3-degenerate graphs supplied with a proper three-coloring. A pair of matched triangles with fixed integral weights supplies a continuum of real entries at constant rank cost.

The real threshold problem remains $\ER$-hard even when complex symmetric border rank is at most $97\%$ of the threshold. An odd-order version gives threshold completeness for symmetric 0--1 quintic tensors and, in every fixed odd order at least three, for a fixed finite alphabet of nonnegative integers.
\end{abstract}
\medskip
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lll@{}}
\toprule
Decision & Complexity & Result\\
\midrule
Border rank at most $r$ & $\ER$-complete & Theorem~\ref{in:main}\\
Border rank equal to $r$ & $\mathrm D(\ER)$-complete & Theorem~\ref{bi:diff}\\
Parity of border rank & $\mathsf P^{\ER}_{\parallel}$-complete & Theorem~\ref{bi:parity}\\
Strict comparison & $\mathsf P^{\ER}_{\parallel}$-complete & Theorem~\ref{bi:compare}\\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{.92\linewidth}
\footnotesize
All four rows apply to both real border ranks on symmetric $0$--$1$ cubic tensors. The last two rows use parallel queries to real feasibility. On the smooth family, the corresponding bit result concerns the bit of weight two.
\end{minipage}
\end{center}
\newpage
\tableofcontents

\section{A real feasibility problem in a cubic}
\label{in:start}

Suppose a real cubic can be approximated arbitrarily well by sums of $r$ cubes of real linear forms. The linear forms need not converge, and their coefficients can become arbitrarily large. How hard is it to decide whether such approximations exist, given just a list of the nonzero entries of the symmetric tensor of the cubic?

The following family already exhibits the full difficulty of real polynomial feasibility. Start with a graph $G$ and introduce just two variables beyond its vertex set. Write
\begin{equation}\label{in:graph}
 F_G=\sum_{i\in V(G)}x_i^3+
 6z\sum_{\{i,j\}\in E(G)}x_ix_j+3z^2w.
\end{equation}
There are no real parameters in the input. The coefficient six records the six orders of a triple of distinct indices. The coefficient three records the three orders of $z,z,w$. In particular the associated array has entries in $\{0,1\}$. The number of variables grows, and the restriction to zeros and ones concerns the array before like monomials are collected.

Here and throughout, $\ER$ is the class of decision problems polynomial-time many-one reducible to the truth of existential sentences over the ordered real field. Reductions in the paper are deterministic polynomial-time many-one reductions, with finite binary encodings. A threshold is a nonnegative integer given in binary. We use standard explicit arrays, or lists of positions with the dimension charged in unary. For fixed order the two descriptions are polynomially equivalent. The word \emph{real} applies to the approximations as well as the input. Passing to a complex algebraic closure of the set of low-rank tensors changes the question.

\begin{theorem}[Cubic thresholds]\label{in:main}
Each of the following decision problems on symmetric $0$--$1$ tensors of order three is $\ER$-complete.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Is the array a limit of sums of at most $r$ real decomposable tensors?
\item Is it a limit of sums of at most $r$ real symmetric cubes?
\end{enumerate}
The same reduction works for both. Its outputs can be restricted to \eqref{in:graph} on $2$-vertex-connected, $3$-degenerate graphs with a supplied proper three-coloring. Alternatively the outputs can be required to have all diagonal entries one and define a smooth hypersurface over $\mathbb C$. In both versions the number of nonzero ordered entries is linear in the side length.
\end{theorem}

The exact rank and border rank questions already have an extensive complexity literature. The closest earlier results are real completeness with two equal factors \cite[Corollary~14.4]{meUnit} and constant-factor NP-hardness on smooth symmetric cubics \cite[Theorem~10.1]{foFinite}. Section~\ref{li:scope} compares the hypotheses and guarantees.

The two restrictions in the last assertion give different useful forms of the problem. On the first family the two border ranks agree exactly. On the second, either answer determines the same integer after a simple rounding operation. The smoothness assertion is a restriction on the output of the reduction. We do not need a complexity bound for recognizing smoothness of arbitrary cubics.

\subsection{Reading the answer from a graph}

Write $A$ for the adjacency matrix of $G$. Given a set $S$ of surviving vertices, fill its diagonal with arbitrary real numbers, retaining every off-diagonal entry, including every zero. Pay the rank of this matrix and one unit for each vertex outside $S$. Let $\cost(A)$ be the least possible bill. For example, on a triangle one can pay one by completing to the all-ones matrix. On a three-vertex path one can pay one by discarding the middle vertex. These operations are genuinely different. The path admits no rank-one completion on all three vertices.

\begin{theorem}[Graph interpretation]\label{in:graphthm}
For every simple graph on $n\ge1$ vertices,
\[
 \brank(F_G)=\sbrank(F_G)=n+2+\cost(A).
\]
Testing $\cost(A)\le K$ is $\ER$-complete. So is the version in which all vertices must survive. The same hardness restrictions on the graph as in Theorem~\ref{in:main} apply to both tests.
\end{theorem}

The unit price comes from Euclidean closure. A diagonal entry tending to infinity can account for a whole row and column at a cost of one rank. Conversely, a sequence of diagonal completions of bounded rank can lose only as many such indices as the rank spent on them. This interpretation explains why a reduction for ordinary completion needs an extra soundness argument for border rank.

There is a second interpretation in terms of simultaneous linear relations. Look for a subspace $U$ of maximum dimension on which
\[
 y_i(Ay')_i=y'_i(Ay)_i
 \qquad(i\in[n],\ y,y'\in U).
\]
The codimension of a largest such space is the cost. A coordinate that vanishes identically on $U$ can be discarded. At any other coordinate the relation determines a diagonal correction. The proof obtains all these relations on \emph{one} subspace from an arbitrary sequence of decompositions. Separate bounds for individual coordinates would lose the desired rank count.

\subsection{Where the real parameters enter}

To see how zeros and ones can encode a continuum, consider the following intermediate calculation. Write $J$ for the $3$ by $3$ all-ones matrix. On six auxiliary indices use the matrix
\[
 B(a)=\begin{pmatrix}aI+J&2I\\2I&(4/a)I+J\end{pmatrix},
 \qquad -12\le a\le-3/2 .
\]
Only its diagonal changes. On each of the two directions orthogonal to the constant vector, the corresponding two-dimensional block has rank one. On the constant vectors the block is invertible. Thus the total rank is four. Connect two outside indices to the last triangle by the same vector of weights, all five. Eliminating the six indices changes the entry between the outside indices by
\[
 -25\,\frac{a(a+3)}{a(a+3)+4}.
\]
This expression passes through zero and covers $[-16,16]$. The outside diagonal entries also change, which is harmless precisely because those entries are free.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \x/\i in {0/1,1.45/2,2.9/3}{
\coordinate (a\i) at (\x,{1.65+0.55*(\i==2)});
\coordinate (b\i) at (\x,{-0.55*(\i==2)});
\draw[sea,very thick] (a\i)--(b\i);
\draw[ink,densely dashed] (-1.5,-1.5)--(b\i) (4.4,-1.5)--(b\i);}
\foreach \r in {a,b}{\draw[thick] (\r1)--(\r2)--(\r3)--cycle;
\foreach \i in {1,2,3}{\fill[ink] (\r\i) circle (2.5pt);}}
\foreach \x/\a in {-1.5/u,4.4/v}{\draw[fill=white] (\x,-1.5) circle (3pt) node[below=3pt] {$\a$};}
\node[right,align=left] at (4.9,1.15) {Triangle edges have weight $1$.\\[4pt]\textcolor{sea}{Matching edges have weight $2$.}\\[4pt]Dashed edges have weight $5$.};
\end{tikzpicture}
\caption{One free off-diagonal pair. The terminals $u,v$ share a variable interaction after elimination. Each pair receives its own six internal indices.}
\label{in:diagram}
\end{figure}

Why can the reduction afford to let the six indices vary so freely? One must exclude cheaper completions, including those obtained by deleting indices. Section~\ref{iv:section} proves the required minimum and explains the role of the real field. The graph construction then removes weights, protects the terminals and forces a four-dimensional system of inner products. The quantitative order of these operations matters. Even one unit saved inside an auxiliary block could allow an extra dimension in that system.

\subsection{The order of the proof}

Sections~\ref{fo:section}--\ref{fo:variants} prove the tensor formula for all real symmetric matrices, independently of the graph reduction. Section~\ref{iv:section} constructs the real interval. Starting in Section~\ref{gr:partial}, we encode bounded real arithmetic in a partially specified symmetric matrix and convert the result to a simple graph. Section~\ref{me:section} deals with the existential complexity of taking a limit. Section~\ref{sy:section} assembles the reductions and quantifies the effect of sharing the last two variables among copies. Section~\ref{bi:section} treats consecutive values and the complexity of individual bits. Section~\ref{od:section} gives an exact higher-order formula using moments of a measure on the line. We end by comparing the conclusions with prior work.

\subsection{A guide to the integer offsets}

The following diagram tracks the quantities a reader needs to reproduce the reduction. The scalar instance is in the bounded arithmetic language of \eqref{gr:inv}. Write $\eta$ for its infeasibility indicator, so that a satisfiable system has $\eta=0$. Let $p$ count table indices, $m$ count the missing pairs after replication, and $g$ count the operations that replace signed units. All three counts are determined before any feasibility question is answered.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
stage/.style={draw=ink,rounded corners=2pt,fill=ink!3,inner sep=6pt,
text width=10.4cm,align=center,font=\small},
flow/.style={-{Stealth[length=2mm]},thick,sea},
tag/.style={right,font=\footnotesize,text=sea}]
\node[stage] (a) at (0,0) {\textbf{Partial table on $p$ indices}\\
Minimum completion rank $4+\eta$};
\node[stage] (b) at (0,-2.1) {\textbf{Free diagonal on $5p+6m$ indices}\\
Minimum cost $4m+4+\eta$};
\node[stage] (c) at (0,-4.2) {\textbf{Simple graph on $N=5p+6m+2g$ vertices}\\
Minimum cost $K+\eta$, with $K=4m+4+g$};
\node[stage] (d) at (0,-6.3) {\textbf{Symmetric cubic in $N+2$ variables}\\
Both real border ranks $N+2+K+\eta$};
\draw[flow] (a.south)--node[tag]{Replicate and fill pairs} (b.north);
\draw[flow] (b.south)--node[tag]{Remove integer weights} (c.north);
\draw[flow] (c.south)--node[tag]{Introduce the variables $z,w$} (d.north);
\end{tikzpicture}
\caption{The rank paid at each stage. In the two middle boxes the cost is the same with or without deletions. The extra unit in the infeasible case is proved in Theorem~\ref{bi:one}.}
\end{figure}

Read downward for upper bounds. A bounded solution gives an inner product table. Its missing pairs are filled by six-row blocks, and unit replacements remove the weights. When there is no solution a single additional Gram coordinate repairs the table. Read upward for lower bounds. A short tensor approximation determines simultaneous linear relations. These give a completion with possible deletions. Undoing the signed units and eliminating the six-row blocks leaves enough representatives to recover a rank-four table whenever the alleged rank is at the yes threshold. The anchors then force a real solution.

\section{An exact formula for ordinary and symmetric border rank}
\label{fo:section}

The bridge to cubic tensors uses two more coordinates than the matrix it starts with. One of them, $z$, records the matrix in a slice. The other, $w$, allows us to account for both extra coordinates in a lower bound. We will also use the proof when the cubic is modified to define a smooth hypersurface.

We work over $\mathbb R$. All closures in this section are Euclidean. The ordinary border rank of a trilinear form is the least length of a sum of products of three linear forms, one per slot, that can approach it arbitrarily closely. We allow different linear forms in the three slots. The symmetric version requires the same form in all three. A real coefficient of either sign on a symmetric summand can be absorbed by taking its real cube root. We use $\underline R$ and $\underline R_{\mathrm{sym}}$ for these two ranks here. A cubic $F$ stands for the symmetric trilinear form with diagonal evaluation $F$, so an entry at three distinct ordered indices is one sixth of the corresponding monomial coefficient.

For a real symmetric matrix $Q$ of order $n\ge 1$, write $[n]=\{1,\ldots,n\}$ and set
\begin{equation}\label{fo:budget}
 b_{\mathbb R}(Q)
 =\min_{\substack{S\subseteq[n]\\D\ \mathrm{diagonal\ on}\ S}}
 \left(n-|S|+\operatorname{rank}(Q_{SS}-D)\right).
\end{equation}
The rank of an empty matrix is zero. All diagonal corrections in this minimum are real. No definiteness constraint is imposed. We call the value in \eqref{fo:budget} the cost. It is unchanged by a preliminary change of the diagonal or by multiplying the matrix by a nonzero scalar. It satisfies $0\le b_{\mathbb R}(Q)\le n-1$, as we may retain a single index and cancel its diagonal. Define
\begin{equation}\label{fo:cubic}
 F_Q(x,z,w)=\sum_{i=1}^n x_i^3+3z\,x^{\mathsf T}Qx+3z^2w .
\end{equation}

\begin{theorem}\label{fo:main}
For every real symmetric $Q$ and every $c\in\mathbb R$,
\begin{equation}\label{fo:main_eq}
 \underline R(F_Q+cz^3)=\underline R_{\mathrm{sym}}(F_Q+cz^3)
      = n+2+b_{\mathbb R}(Q).
\end{equation}
Moreover, the ordinary lower bound still holds after one drops the row indexed by $w$ in the second slot.
\end{theorem}

The scalar $c$ can be removed by a shear of $w$. Keeping it visible will be useful for the smooth variants. The equality of ordinary and symmetric border rank here is a property of this family. It is proved in unbounded dimension without assuming that an optimal unrestricted approximation can be symmetrized. For comparison, results for complex cubic surfaces and for small symmetric border rank are given by Seigal \cite{foSeigal}.

The matrix cost and two bounds for a related family occur in \cite[Section~10.1, Proposition~10.3]{foFinite}. In degree three the form there is $\sum_i x_i^3+3z\,x^{\mathsf T}Qx+z^3$ for a graph matrix. Its lower bound uses a contraction subspace and its upper bound uses a completion without deletions. We give a real proof, accounting for all limiting completions. In the new pencil one extra column forces the contraction coordinate for $z$ to vanish on a common subspace. Another column determines the contraction coordinate for $w$. These are the two dimensions that allow the lower bound to meet the symmetric upper bound. The argument uses the mechanism of \cite[Theorem~2.3]{foGanz}. We give the elementary linear algebra needed here, including the limiting step.

\subsection{The matrix cost as the dimension of a subspace}

A coordinate functional may vanish identically on a subspace even though the corresponding row of $Q$ does not. The following characterization accounts for this possibility.

\begin{lemma}\label{fo:plane}
The largest dimension of a real linear space $U\subseteq\mathbb R^n$ such that
\begin{equation}\label{fo:wedges}
 (Qy)_i\,y'_i=(Qy')_i\,y_i
 \qquad (y,y'\in U,\ i\in[n])
\end{equation}
is $n-b_{\mathbb R}(Q)$.
\end{lemma}

\begin{proof}
Fix $S,D$ and embed $\ker(Q_{SS}-D)$ in $\mathbb R^n$ by zero extension. On each retained coordinate, $(Qy)_i=D_{ii}y_i$. On the remaining coordinates both $y_i$ and $y'_i$ vanish. This space satisfies \eqref{fo:wedges}, with dimension $|S|-\operatorname{rank}(Q_{SS}-D)$.

Conversely, let $S$ be the union of the supports of all vectors of a space $U$ satisfying \eqref{fo:wedges}. For each $i\in S$ choose $u^{(i)}\in U$ with $u^{(i)}_i\ne0$. Take
\[
 d_i=\frac{(Qu^{(i)})_i}{u^{(i)}_i}.
\]
Using $y'=u^{(i)}$ shows $(Qy)_i=d_i y_i$ for every $y\in U$. Restriction to $S$ embeds $U$ in $\ker(Q_{SS}-\operatorname{diag}(d_i))$. The resulting inequality
\[
 n-|S|+\operatorname{rank}(Q_{SS}-\operatorname{diag}(d_i))
 \le n-\dim U
\]
proves the claim. We have made no assertion about $(Qy)_i$ outside $S$.
\end{proof}

\begin{corollary}\label{fo:add}
For real symmetric blocks $Q_1,\ldots,Q_j$,
\[
 b_{\mathbb R}(Q_1\oplus\cdots\oplus Q_j)=
 \sum_{\nu=1}^j b_{\mathbb R}(Q_\nu).
\]
\end{corollary}

\begin{proof}
Every retained set and diagonal in \eqref{fo:budget} split over the blocks, and each choice on a block can be made independently. The rank of the resulting block matrix is the sum of the individual ranks.
\end{proof}

\subsection{Closing the diagonal completion problem}

View the space of real symmetric matrices modulo diagonal matrices as the Euclidean space of their strict upper triangles. Denote the projection by $\pi$. The image of a real determinantal locus under this projection need not be closed. Its closure has a direct description.

\begin{proposition}\label{fo:closure}
For every integer $k\ge0$,
\begin{equation}\label{fo:closure_eq}
 \overline{\{\pi(A): A=A^{\mathsf T},\ \operatorname{rank}A\le k\}}
   =\{\pi(Q): Q=Q^{\mathsf T},\ b_{\mathbb R}(Q)\le k\}.
\end{equation}
The same set is described by the existence of $\alpha,\beta\in\mathbb R^n$ with
\begin{equation}\label{fo:circles}
 \alpha_i^2+\beta_i^2=1\quad(i\in[n]),\qquad
 \operatorname{rank}\bigl(\operatorname{diag}(\alpha)Q+
                 \operatorname{diag}(\beta)\bigr)\le k .
\end{equation}
\end{proposition}

\begin{proof}
For given parameters put $S=\{i:\alpha_i\ne0\}$. Each index outside $S$ has a row with the sole nonzero entry $\beta_i=\pm1$ in its own column. Clear these columns using these rows, then divide the remaining rows by their nonzero coefficients $\alpha_i$. The rank in \eqref{fo:circles} becomes
\[
 n-|S|+\operatorname{rank}
 \bigl(Q_{SS}+\operatorname{diag}(\beta_i/\alpha_i)_{i\in S}\bigr).
\]
Conversely, to represent a diagonal correction $D$ on $S$ take normalized pairs proportional to $(1,-D_{ii})$ on $S$ and $(0,1)$ off $S$. Thus \eqref{fo:circles} describes the right side of \eqref{fo:closure_eq}. For a convergent sequence of off-diagonal data choose representatives with diagonal zero. The parameters have a convergent subsequence in a product of circles, and the minors giving the rank constraint pass to the limit. This proves closedness. Since a completion of rank at most $k$ is allowed with no deletion, the left side is included in the right side.

For the reverse inclusion fix a choice attaining cost at most $k$ and list the retained indices first. Write $J=[n]\setminus S$,
\[
 A=Q_{SS}-D,\qquad B=Q_{SJ},\qquad H_t=Q_{JJ}+tI_{|J|}.
\]
If $J$ is empty the conclusion is immediate. Otherwise $H_t$ is invertible for all sufficiently large positive $t$, and its inverse tends to zero. Consider the symmetric matrix
\begin{equation}\label{fo:escape}
 A_t=
 \begin{pmatrix}
 A+BH_t^{-1}B^{\mathsf T}& B\\
 B^{\mathsf T}&H_t
 \end{pmatrix}.
\end{equation}
Subtracting $BH_t^{-1}$ times the bottom rows from the top rows and then performing the transposed column operation gives $A\oplus H_t$. Thus $\operatorname{rank}A_t=\operatorname{rank}A+|J|\le k$. Its off-diagonal entries tend to those of $Q$, as required.
\end{proof}

In particular, each deleted index can be represented by one diagonal entry escaping to infinity. The retained block in \eqref{fo:escape} changes slightly during the limit. Requiring that block to stay fixed would discard exactly the flexibility that closure gives. The next example isolates this distinction.

\begin{example}\label{fo:star}
Take the adjacency matrix of a star with at least two leaves. Deleting the center gives cost one, and a nonzero edge precludes cost zero. Yet no symmetric rank-one matrix has exactly the given off-diagonal entries. Indeed such a matrix is a nonzero multiple of $vv^{\mathsf T}$. The prescribed edges force every coordinate of $v$ to be nonzero, in conflict with a pair of leaves. The adjacency matrix itself has rank two. With leaves first, \eqref{fo:escape} here gives
\[
 \begin{pmatrix}
 t^{-1}\mathbf 1\mathbf 1^{\mathsf T}&\mathbf 1\\
 \mathbf 1^{\mathsf T}&t
 \end{pmatrix},
\]
of rank one for every positive $t$. Thus an exact rank-one completion fails even though a rank-one limit of projected data exists.
\end{example}

\subsection{A second-order limit with arbitrary signature}

We give a degree-independent version of the upper-bound calculation. For degrees other than three, a weighted power means $a\ell^d$ with $a\in\mathbb R$. In every odd degree a weight can be absorbed in $\ell$. We count the weighted summands explicitly to preserve all signs.

\begin{lemma}\label{fo:jet}
Let $d\ge3$, let $z,L$ be linear forms, let $q$ be a real quadratic form of matrix rank $b$, and let $c\in\mathbb R$. Then
\begin{equation}\label{fo:jet_eq}
 \binom d2 z^{d-2}q+d z^{d-1}L+c z^d
\end{equation}
is a Euclidean limit of sums of at most $b+2$ weighted real $d$th powers. The forms $z,L$ and the variables of $q$ may be linearly dependent.
\end{lemma}

\begin{proof}
By diagonalization write $q=\sum_{i=1}^b a_i \ell_i^2$ with $a_i\in\mathbb R\setminus\{0\}$. For $t\ne0$ start with $b$ terms
\[
 S_t=t^{-2}\sum_{i=1}^b a_i (z+t\ell_i)^d .
\]
With $a=\sum_i a_i$, $V=\sum_i a_i\ell_i$, the expansion is
\[
 S_t=t^{-2}a z^d+d t^{-1}z^{d-1}V+\binom d2 z^{d-2}q+O(t),
\]
where the bound holds coefficientwise as $t\to0$. The unwanted terms and all prescribed lower-order corrections can be combined in one tangent direction. Put
\[
 L_t=L-t^{-1}V+d^{-1}(c-t^{-2}a)z .
\]
Then $S_t+d z^{d-1}L_t$ tends to \eqref{fo:jet_eq}. For each fixed $t$ the correction is the limit of the difference of two weighted powers
\[
 \frac{(z+hL_t)^d-z^d}{h}\quad(h\to0).
\]
This gives the result by closedness. Explicitly, one can take $h=t^5$. Indeed each term of order $j\ge2$ in the difference quotient has coefficient size $O(|t|^{5(j-1)-2j})$, which tends to zero. The same computation works with the empty sum when $b=0$.
\end{proof}

\begin{remark}
The real field matters in this step. A sum of unweighted squares could lose the negative eigenspace of $q$. The calculation uses the signed coefficients already in the diagonalization. Only the final powers have their weights absorbed. At no point is a real square root of a negative coefficient required.
\end{remark}

\begin{proposition}\label{fo:upper}
For every $Q$ as in Theorem~\ref{fo:main},
\[
 \underline R_{\mathrm{sym}}(F_Q+cz^3)\le n+2+b_{\mathbb R}(Q).
\]
\end{proposition}

\begin{proof}
Suppose first that $D=\operatorname{diag}(d_1,\ldots,d_n)$ satisfies $\operatorname{rank}(Q-D)=b$. Subtract the $n$ cubes $(x_i+d_i z)^3$. The remainder is
\[
 3z\,x^{\mathsf T}(Q-D)x
   +3z^2\left(w-\sum_{i=1}^n d_i^2 x_i\right)
   +\left(c-\sum_{i=1}^n d_i^3\right)z^3 .
\]
Lemma~\ref{fo:jet} gives the upper bound $n+2+b$. No hypothesis has been imposed on the sign or size of the diagonal entries.

Now put $b=b_{\mathbb R}(Q)$ and use Proposition~\ref{fo:closure}. Take $A_j$ of rank at most $b$ with $\pi(A_j)\to\pi(Q)$. Form $Q_j$ by replacing the diagonal of $A_j$ with that of $Q$. Then $Q_j\to Q$, and $D_j=Q_j-A_j$ is diagonal. The preceding argument with $Q_j,D_j$ shows that every $F_{Q_j}+cz^3$ belongs to the same closed set of symmetric border rank at most $n+2+b$. The coefficients of the forms converge to the desired coefficients. The potentially unbounded entries of $D_j$ have disappeared before this last limit.
\end{proof}

\section{A common subspace for all columns}
\label{fo:lower}

The upper bound only uses approximations by symmetric tensors. For the lower bound we allow all three factors to vary independently. The crucial point is that the same subspace works both for the leading square block and for every extra column. Using separate subspaces would spend the codimension bound more than once.

\subsection{A rectangular contraction lemma}

Let $A$ be a finite-dimensional real vector space. A matrix $B(a)$ of linear forms in $a\in A$ is viewed as a tensor by taking $a$ as the argument in its first slot. An ordinary rank-one summand is a matrix of the form $\ell(a)bc^{\mathsf T}$ for fixed vectors $b,c$ and a linear functional $\ell$. The following version of the common-subspace argument from \cite[Theorem~2.3]{foGanz} only requires ordinary border rank.

\begin{lemma}\label{fo:common}
Let $m\ge1$, $h\ge0$, and let
\[
 B(a)=\begin{pmatrix} M(a)&N(a)\\r(a)&v(a)\end{pmatrix}
\]
have $m+1$ rows and $m+h$ columns, with $M$ of size $m\times m$ and $r$ a single row. Suppose that some $u\in A$ satisfies $M(u)=I_m$ and $r(u)=0$. If $\underline R(B)\le m+k$, there is a linear subspace $L\subseteq A$ of codimension at most $k$ with
\begin{align}
 r(a)M(b)&=r(b)M(a) &&(a,b\in L), \label{fo:comm}\\
 v(a)&=r(a)N(u) &&(a\in L). \label{fo:extra}
\end{align}
For $h=0$ only \eqref{fo:comm} is required.
\end{lemma}

\begin{proof}
The slice at $u$ has matrix rank at least $m$. Any limit of sums of fewer than $m$ products would have all its $m$-minors zero at $u$. Thus $k\ge0$.

First assume an exact length $s=m+k$ expression, with every first factor nonzero at $u$. We may pad with terms having zero second factor. Rescale the first factors to take value one at $u$, moving the scalars into the second factors. We then have
\[
 B(a)=\begin{pmatrix}P\\p\end{pmatrix}
       D(a)\begin{pmatrix}C&C'\end{pmatrix},
 \qquad D(u)=I_s,
\]
where $D$ is diagonal of size $s$, $P$ is $m\times s$, $p$ is a single row, and $C,C'$ have $m,h$ columns respectively. In particular
\[
 PC=I_m,\qquad pC=0,\qquad N(u)=PC'.
\]
The matrix $CP$ is a projection with image the $m$-dimensional column space of $C$, so $E=I_s-CP$ has rank $k$. The map $a\mapsto pD(a)E$ takes values in the row space of $E$. Its kernel $L$ therefore has codimension at most $k$. On this kernel,
\begin{equation}\label{fo:key}
 pD(a)=pD(a)CP=r(a)P .
\end{equation}
Multiplication on the right by $D(b)C$ gives
\[
 r(a)M(b)=pD(a)D(b)C.
\]
The diagonal matrices commute. Exchanging $a,b$ gives \eqref{fo:comm} when both are in $L$. Multiplication of \eqref{fo:key} on the right by $C'$ gives \eqref{fo:extra} without another kernel condition.

For a border decomposition, take a sequence of length $s$ expressions converging to $B$. We may assume that no first factor vanishes at $u$. Indeed $u\ne0$, so the complement of the vanishing hyperplane in $A^*$ is dense. For each fixed expression we perturb its factors so little that its change in coefficient norm is at most the reciprocal of its sequence index. This is possible by continuity at that expression, without any boundedness assumption on its factors.

Write $M_j,r_j$ for the corresponding blocks before normalization. For all sufficiently large $j$, $M_j(u)$ is invertible. Multiply the whole pencil on the left by
\[
 \begin{pmatrix}M_j(u)^{-1}&0\\
 -r_j(u)M_j(u)^{-1}&1\end{pmatrix}.
\]
These transformations tend to the identity and give the exact normalization used above. In particular, the transformed extra columns converge to the original extra columns. Apply the exact argument to each transformed expression.

If $k\ge\dim A$, take $L=0$. Otherwise restrict each resulting space to dimension $\dim A-k$ and pass to a convergent subsequence of their orthogonal projectors for a fixed Euclidean structure on $A$. Such projectors are bounded, and the limit is again a symmetric idempotent with the same trace. Write $L$ for its image. Each $a,b\in L$ can be approximated simultaneously by their projections onto the spaces of the subsequence. The two identities pass to the limit since all the evaluations and matrix products are continuous.
\end{proof}

The use of one bottom row is significant. The codimension estimate came from a map into a $k$-dimensional row space. Repeating the same proof with several bottom rows would give one such map for each row. Here we keep a single bottom row and use the extra \emph{columns} to impose the remaining equations.

\subsection{Recovering the two distinguished coordinates}

\begin{proof}[Proof of Theorem~\ref{fo:main}]
Write $a=(y,t,s)$ for an argument in the first slot with $y\in\mathbb R^n$. In the order $x_1,\dots,x_n,z,w$, the full contraction is
\begin{equation}\label{fo:full}
 \begin{pmatrix}
 \operatorname{diag}(y)+tQ & Qy & 0\\
 y^{\mathsf T}Q & s+ct & t\\
 0 & t & 0
 \end{pmatrix}.
\end{equation}
For example, the coefficient $3z^2w$ gives one unit at each permutation of $(z,z,w)$, hence $s$ in the central entry and $t$ in the two neighboring positions involving $w$. The term $3z\,x^{\mathsf T}Qx$ gives $Q$ in the $z$-slice, including its diagonal.

Drop the last row but keep the last column. This is a linear restriction in one factor and cannot increase ordinary border rank, since it preserves products and commutes with limits. Put
\[
 u=(\mathbf 1,0,0),\qquad q=Q\mathbf 1,
\]
where $\mathbf 1$ is the all-ones vector in $\mathbb R^n$. Subtract $q^{\mathsf T}$ times the top $n$ rows from the remaining bottom row. This invertible change gives the blocks
\begin{align*}
 M(a)&=\operatorname{diag}(y)+tQ,&
 N(a)&=\begin{pmatrix}Qy&0\end{pmatrix},\\
 r(a)&=y^{\mathsf T}Q-q^{\mathsf T}M(a),&
 v(a)&=\begin{pmatrix}s+ct-q^{\mathsf T}Qy&t\end{pmatrix}.
\end{align*}
We have $M(u)=I_n$, $r(u)=0$, and $N(u)=(q,0)$.

Let the ordinary border rank of this rectangular pencil be $n+k$. Apply Lemma~\ref{fo:common}. On the resulting space $L$, the second and first columns of \eqref{fo:extra}, in that order, give
\begin{equation}\label{fo:coords}
 t=0,\qquad s=q^{\mathsf T}Qy+r(a)q .
\end{equation}
Once $t=0$, the row $r(a)$ depends only on $y$. Thus projection to $y$ maps $L$ injectively to a subspace $U\subseteq\mathbb R^n$. In particular,
\[
 \dim U=\dim L\ge n+2-k.
\]
On $L$ we have $M(a)=\operatorname{diag}(y)$ and $r_i(a)=(Qy)_i-q_i y_i$. Equation~\eqref{fo:comm} in coordinate $i$ becomes
\[
 ((Qy)_i-q_i y_i)y'_i=((Qy')_i-q_i y'_i)y_i .
\]
The terms involving $q_i$ cancel. Hence $U$ satisfies \eqref{fo:wedges} and Lemma~\ref{fo:plane} yields
\[
 n+2-k\le \dim U\le n-b_{\mathbb R}(Q).
\]
It follows that $k\ge b_{\mathbb R}(Q)+2$. The lower bound for the rectangular restriction holds for the full tensor as well. Every symmetric approximation is an ordinary approximation. Proposition~\ref{fo:upper} now gives equality throughout.
\end{proof}

\begin{corollary}\label{fo:complex}
For complex symmetric $Q$ and complex $c$ the corresponding two complex Euclidean border ranks of $F_Q+cz^3$ equal
\[
 n+2+b_{\mathbb C}(Q),
\]
where $b_{\mathbb C}$ uses the same minimum over complex diagonals. In particular the displayed number is also an upper bound for both border ranks defined using complex Zariski closure.
\end{corollary}

\begin{proof}
In the upper bound the matrices \eqref{fo:escape} still work with $t$ tending to positive real infinity. This direction of Proposition~\ref{fo:closure} uses no normalization of the diagonal parameters. Complex symmetric bilinear forms admit diagonalization by congruence, so the expansion of Lemma~\ref{fo:jet} works with complex coefficients, and all the weights in degree three have complex cube roots. This proves the symmetric upper bound. A Zariski closed set is Euclidean closed, giving the assertion for Zariski closures.

For the lower bound take convergent complex approximations. In Lemma~\ref{fo:common} use Hermitian orthogonal projectors for the compactness argument. The equations of the pencil itself use only bilinear pairings and ordinary transpose throughout, including \eqref{fo:full}. Lemma~\ref{fo:plane} is valid over $\mathbb C$ with the same proof, so the dimension calculation is unchanged.
\end{proof}

\subsection{What the equality counts}

There is a useful distinction between repeating the original tensor in disjoint variables and repeating the matrix while sharing $z,w$. Write $Q^{\oplus j}$ for the block diagonal matrix of $j$ identical copies. With $R_*$ denoting either real border rank,
\begin{equation}\label{fo:repeat}
 R_*(F_{Q^{\oplus j}})-2=j\bigl(R_*(F_Q)-2\bigr).
\end{equation}
Indeed the left side is $jn+b_{\mathbb R}(Q^{\oplus j})$ by Theorem~\ref{fo:main}, and Corollary~\ref{fo:add} evaluates the cost. The same argument permits unequal blocks. In polynomial terms one takes separate lists of $x$-variables but includes $3z^2w$ only once.

\begin{example}\label{fo:matching}
If a graph is the disjoint union of $j$ nontrivial stars and any number of isolated vertices, its adjacency matrix has cost $j$. Each star with at least two leaves is covered by Example~\ref{fo:star}, and the matrix for a single edge has cost one by completing it to the all-ones matrix. Thus the two ranks in \eqref{fo:main_eq} are $n+2+j$. The same values occur if we replace each of the stars by a complete graph on the same vertex set. The latter blocks have rank-one completions without deletions. In particular the tensor formula cannot in general detect whether an optimal matrix value requires passing to a limit.
\end{example}

\begin{example}\label{fo:zero}
Take $Q=0$ and $c=0$. The formula gives both border ranks $n+2$. The ordinary tensor rank exceeds $n+2$. Indeed the space of first-slot contractions in \eqref{fo:full} now consists of
\[
 \operatorname{diag}(y)\oplus\begin{pmatrix}s&t\\t&0\end{pmatrix}.
\]
It has dimension $n+2$. A decomposition of length $n+2$ would place it in the span of $n+2$ matrices of rank at most one. Equality of dimensions forces all of these matrices to lie in the contraction space. But every matrix of rank at most one in that space has $t=0$, by the lower right minor. They cannot span it. For an upper bound observe
\[
 3z^2w=\tfrac12(z+w)^3-\tfrac12(z-w)^3-w^3.
\]
Hence the ordinary and symmetric tensor ranks are both exactly $n+3$. Even the diagonal starting matrix already requires the distinction between rank and border rank.
\end{example}

\section{Smooth cubic variants and exact threshold recovery}
\label{fo:variants}

The point with $w=1$, $x=z=0$ is singular on $F_Q+cz^3=0$. This is precisely the singular locus over $\mathbb C$. The partial derivative with respect to $w$ forces $z=0$, and then the $x$-derivatives force $x=0$. We give two variants with smooth hypersurfaces. Each retains the full decision information in the matrix cost, though the rank bounds themselves have a small interval of uncertainty.

Consider the cubics
\begin{align}
 H_Q(x,z,w)&=F_Q(x,z,w)+z^3+w^3, \label{fo:h}\\
 J_Q(x,z)&=\sum_{i=1}^n x_i^3+3z\,x^{\mathsf T}Qx+z^3. \label{fo:j}
\end{align}
For an adjacency matrix $Q$ both symmetric arrays are binary. Each edge $\{i,j\}$ contributes the six permutations of $(x_i,x_j,z)$, each with value one. The pure cubes contribute diagonal entries, and the term $3z^2w$ in $H_Q$ contributes three more entries disjoint from the others. As before, $R_*$ means either ordinary or symmetric real Euclidean border rank.

\subsection{A smoothness test over the integers}

\begin{lemma}\label{fo:modtwo}
If $Q$ is integral, symmetric and has zero diagonal, both hypersurfaces in \eqref{fo:h} and \eqref{fo:j} are smooth over $\mathbb C$.
\end{lemma}

\begin{proof}
Divide all first derivatives by three. For $H_Q$ the resulting integral quadrics are
\[
 x_i^2+2z(Qx)_i\quad(i\in[n]),\qquad
 x^{\mathsf T}Qx+2zw+z^2,\qquad z^2+w^2.
\]
For $J_Q$ omit the last quadric and the term $2zw$. Since $Q$ is symmetric with zero diagonal, the coefficients of $x^{\mathsf T}Qx$ are even. In either list the reductions modulo two therefore span all the squares of the individual variables, using the sum of the last two reduced quadrics to obtain $w^2$ when needed.

Here is a direct lifting argument. Let $p$ be the number of variables in the list under consideration. Multiply each integral quadric by all monomials of degree $p-1$ and write the products in the monomial basis of degree $p+1$. Over $\mathbb F_2$ their coefficient vectors span that entire space. Indeed every monomial of degree $p+1$ contains a square. Thus a minor of order equal to the number of degree $p+1$ monomials is odd. The products also span over $\mathbb C$. Any common zero of the original quadrics consequently annihilates the $(p+1)$st power of every variable, forcing the zero vector. This rules out a projective singular point.
\end{proof}

\subsection{A one-unit interval with the extra variable}

\begin{proposition}\label{fo:smooth}
For every real symmetric $Q$,
\begin{equation}\label{fo:hbound}
 n+2+b_{\mathbb R}(Q)\le R_*(H_Q)\le n+3+b_{\mathbb R}(Q).
\end{equation}
In particular for every integer $k$,
\[
 b_{\mathbb R}(Q)\le k
 \quad\Longleftrightarrow\quad
 R_*(H_{Q\oplus Q})\le 2n+3+2k .
\]
\end{proposition}

\begin{proof}
After the row indexed by $w$ is removed, the extra summand $w^3$ has zero image. The rectangular lower bound in Theorem~\ref{fo:main} with $c=1$ applies unchanged. For the symmetric upper bound add one copy of $w^3$ to each approximation to $F_Q+z^3$. For two copies of $Q$ the cost is $2b_{\mathbb R}(Q)$. A cost at most $k$ for $Q$ gives the stated upper threshold, and a cost at least $k+1$ gives a lower bound $2n+4+2k$.
\end{proof}

\subsection{A two-unit interval without the extra variable}

The second variant is the degree-three specialization of the smooth family in \cite[Section~10.1]{foFinite}. It gives a different tradeoff. Now the entire pair of variables $z,w$ is replaced by a single variable $z$. We give the real argument, allowing the upper bound to use matrix deletions as well.

\begin{proposition}\label{fo:smoothplain}
For every real symmetric $Q$,
\begin{equation}\label{fo:jbound}
 n+b_{\mathbb R}(Q)\le R_*(J_Q)\le n+2+b_{\mathbb R}(Q).
\end{equation}
In particular for every integer $k$,
\[
 b_{\mathbb R}(Q)\le k
 \quad\Longleftrightarrow\quad
 R_*(J_{Q^{\oplus3}})\le 3n+2+3k .
\]
\end{proposition}

\begin{proof}
Set $w=0$ in the symmetric approximations to $F_Q+z^3$ to obtain the upper bound. For the lower bound restrict the first and third arguments of $J_Q$ to the $x$-coordinates, keeping the entire second argument. The pencil becomes
\[
 \begin{pmatrix}\operatorname{diag}(y)\\y^{\mathsf T}Q\end{pmatrix}.
\]
Subtract $q^{\mathsf T}$ times the top rows from the bottom row, with $q=Q\mathbf1$ as before. This is the normalization of Lemma~\ref{fo:common} with $u=\mathbf 1$ and $h=0$. If the rectangular tensor has ordinary border rank $n+j$, that lemma gives a subspace of dimension at least $n-j$ on which \eqref{fo:comm} holds. The same cancellation as in the proof of Theorem~\ref{fo:main} gives \eqref{fo:wedges}. By Lemma~\ref{fo:plane}, $j\ge b_{\mathbb R}(Q)$. Finally, on three blocks the lower bound if $b_{\mathbb R}(Q)\ge k+1$ is $3n+3+3k$, strictly larger than the upper bound for $b_{\mathbb R}(Q)\le k$.
\end{proof}

The thresholds in these two propositions need no promise on how close a completion can be to achieving the optimum without deletions. More explicitly,
\[
 b_{\mathbb R}(Q)=
 \left\lfloor\frac{R_*(H_{Q\oplus Q})-2n-2}{2}\right\rfloor
 =
 \left\lfloor\frac{R_*(J_{Q^{\oplus3}})-3n}{3}\right\rfloor .
\]
The repeated matrix is still a simple graph adjacency matrix whenever the original one is. The smoothness lemma then applies to both constructions. These formulas recover a common integer from the two notions of border rank without requiring them to coincide on the smooth variants.

\section{Real intervals from two matched cliques}\label{iv:section}

A partial matrix problem permits one to leave a pair of symmetric
off-diagonal positions unspecified. In a free-diagonal problem we must
supply both positions. We seek a fixed matrix for which elimination of
some internal coordinates has the effect of leaving that pair free,
at least in a bounded range. There are two requirements. The internal
coordinates must have a known minimum cost even if they can be deleted.
At this minimum cost, with no deletions, they must be able to produce
every correction in an interval. A finite collection of possible
corrections would suffice for many discrete reductions. Here the
continuum is essential to the construction.

This section gives an explicit integer matrix for the purpose.
We also determine the full range of a scalar obtained from this
matrix and the precise dependence of its minimum cost on the field.
The calculation has one parameter, a weight on a perfect matching.
The order six example used below consists of two triangles joined by
three edges of weight two. It is useful that the triangles are
\emph{internally} unweighted.

\subsection{The quantity to be varied}

Write $\mathbf 1_k$ for the all-ones column of height $k$, and
$J_k=\mathbf 1_k\mathbf 1_k^\top$. We suppress the subscript
when the dimension is fixed. For a real symmetric matrix $C$ and a
column $h$ in its image, put
\begin{equation}\label{iv:response}
 \rho_h(C)=h^\top y,\qquad Cy=h.
\end{equation}
Indeed any two solutions differ by a kernel vector $v$, and
$h^\top v=y^\top Cv=0$. The value depends on the whole bilinear
form, including its signs. In particular the set of available values
need not lie in the nonnegative half-line.

To see the use of \eqref{iv:response}, let $u$ be a column indexed by
some further coordinates, called terminals, and let $D$ be any
symmetric matrix on the terminals. Direct multiplication gives
\begin{align}
 &\begin{pmatrix} I&0\\ -uy^\top&I\end{pmatrix}
 \begin{pmatrix} C&hu^\top\\ uh^\top&D\end{pmatrix}
 \begin{pmatrix} I&-yu^\top\\0&I\end{pmatrix}
 \notag\\
 &\hspace{35mm}=
 \begin{pmatrix} C&0\\0&D-\rho_h(C)uu^\top\end{pmatrix}.
 \label{iv:eliminate}
\end{align}
There is no nonsingularity assumption on $C$. Both outside factors
on the left have inverse given by reversing the sign of their
off-diagonal block. With $u$ equal to the sum of two different
coordinate vectors, the only off-diagonal entries changed are the
two positions we wish to leave unspecified. The two corresponding
diagonal entries can absorb their corrections because they are free.
Replacing $h$ by $Lh$ multiplies the correction by $L^2$.

A condition on the column space is built into this procedure.
For a completed matrix $C$ that fails to contain $h$ in its image,
\eqref{iv:response} is undefined. We will characterize the matrices
at minimum rank satisfying the column condition. In a converse
argument, where we have no control of the competing completion,
we will only use a lower bound without the column condition.

\subsection{An exact cost formula}

For $k\ge 3$ and a nonzero scalar $w$ define the symmetric matrix
\begin{equation}\label{iv:cliques}
 B_k(w)=
 \begin{pmatrix}
 J_k-I_k & w I_k\\
 w I_k & J_k-I_k
 \end{pmatrix}.
\end{equation}
Call the first $k$ indices the upper set and the others the lower
set. We use the labels $1,\ldots,k$ within each set, so two
indices in opposite sets have a nonzero prescribed entry exactly
when their labels agree. For a field $K$ write $b_K$ for the minimum
of the number of deleted indices plus the rank after filling the
remaining diagonal over $K$.

\begin{theorem}\label{iv:family}
Let $K$ be a field of characteristic zero, $w\in K^\times$ and
$k\ge 3$. The minimum rank of a diagonal completion of $B_k(w)$
equals $b_K(B_k(w))$. Their common value is
\[
 \begin{cases}
 k &\text{if } X^2+kX+w^2 \text{ has a root in } K,\\
 k+1&\text{otherwise.}
 \end{cases}
\]
Every strategy deleting at least one index costs at least $k+1$.
In the first case the completions of rank $k$ are precisely
\begin{equation}\label{iv:normal}
 C(a)=
 \begin{pmatrix}
 aI_k+J_k&wI_k\\
 wI_k&(w^2/a)I_k+J_k
 \end{pmatrix}
\end{equation}
for the roots $a$ of the displayed polynomial.
\end{theorem}

We separate the two reasons for the lower bound. One uses the zero
pattern across the matching. The other uses the values on the
matching and distinguishes the real and complex fields.

\begin{lemma}\label{iv:deletions}
After $j\ge1$ deletions the rank of every completion of the retained
principal matrix is at least $k+1-j$.
\end{lemma}

\begin{proof}
It suffices to consider $1\le j\le k$. Let $U,V\subseteq
\{1,\ldots,k\}$ be the retained labels in the upper and lower
sets, respectively, and put $S=U\cap V$. Then
\[
 |S|=2k-j-|U\cup V|\ge k-j.
\]
The rows in the upper set and columns in the lower set indexed
by $S$ give the invertible submatrix $wI_{|S|}$. If the inequality
is strict this proves the result. Suppose then that $|S|=k-j$.
In this case every label occurs at least once, and some label
occurs just once because $j$ is positive.

If $S$ is nonempty, interchange upper and lower sets if necessary
and choose $i\in U\setminus V$ and $\ell\in S$. Use upper rows
$S$ followed by upper row $i$, and lower columns $S$ followed by
upper column $\ell$. This gives a matrix
\[
 \begin{pmatrix}
 wI_{|S|}& *\\
 0&1
 \end{pmatrix}.
\]
The bottom right entry is forced since $i\ne\ell$. Even though
one of the starred entries is a free diagonal entry, the determinant
is $w^{|S|}$. If $S$ is empty, then $j=k$ and the $k$ retained
indices include two in the same set because $k\ge3$. Their prescribed
entry is one, giving the required rank of at least one.
\end{proof}

For the remaining argument take \emph{arbitrary} diagonal completions
of the two cliques and write
\[
 P=\operatorname{diag}(a_1,\dots,a_k)+J,\qquad
 R=\operatorname{diag}(b_1,\dots,b_k)+J,\qquad
 C=\begin{pmatrix}P&wI\\wI&R\end{pmatrix}.
\]
Thus the variables here are the diagonal entries shifted by one.
The rank is controlled by an ordinary matrix product
\begin{equation}\label{iv:product}
 M=RP-w^2 I,\qquad
 \operatorname{rank}C=k+\operatorname{rank}M.
\end{equation}
In fact, for a kernel vector with upper part $v$ and lower part
$v'$, the first equation gives $v'=-Pv/w$ and the second reduces
to $Mv=0$. The identification of kernels proves \eqref{iv:product}
even if one of the diagonal blocks is singular. The entries are
\begin{equation}\label{iv:entries}
 M_{ij}=b_i+a_j+k+\delta_{ij}(b_i a_i-w^2).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{iv:family}]
Without deletions the rank is at least $k$ by \eqref{iv:product}.
If equality holds, $M=0$. For any two rows choose a column
different from both labels. Comparing their off-diagonal entries
in this column shows that all $b_i$ equal a common $b$. The
transpose argument gives a common $a$ for the $a_j$. Thus
\[
 a+b+k=0,\qquad ab=w^2.
\]
In particular $a$ is nonzero and satisfies $a^2+ka+w^2=0$.
Conversely for every $a\ne0$, using $b=w^2/a$ gives
\begin{equation}\label{iv:scalar}
 M=(a+w^2/a+k)J.
\end{equation}
It follows that $C(a)$ has rank $k$ for each root and rank
$k+1$ for every other nonzero $a$. This proves all claims for
ordinary completions. Lemma~\ref{iv:deletions} shows that allowing
deletions does not improve the optimum.
\end{proof}

\begin{remark}\label{iv:field}
The discriminant is $k^2-4w^2$. When $k=3$ and $w=2$ it is
$-7$. In particular the six-row array has only two rank-three
completions over $\mathbb C$. They are exchanged by conjugation.
Over $\mathbb R$ the minimum rank is four, and it remains four
in the deletion model. This example uses precisely the same
off-diagonal entries in both fields. When $w=k/2$ the two roots
coalesce and one rank-$k$ completion remains over $\mathbb R$.
\end{remark}

\subsection{All optimal completions with the specified column}

We now take $K=\mathbb R$ and $|w|>k/2$. Put
\[
 h=\binom{0}{\mathbf 1_k}.
\]
The zero denotes a column of height $k$. While $h$ will remain
fixed, all $2k$ diagonal entries of $C$ are a priori available
to vary. The following result accounts for all these degrees of
freedom at once.

\begin{proposition}\label{iv:range}
Among ordinary diagonal completions $C$ of $B_k(w)$ of rank
$k+1$, those with $h\in\operatorname{im}C$ are precisely the
matrices $C(a)$ of \eqref{iv:normal} with $a\in\mathbb R\setminus
\{0\}$. The range of \eqref{iv:response} on these matrices is
\begin{equation}\label{iv:fullrange}
 \left[-\frac{k^2}{4w^2-k^2},\,1\right).
\end{equation}
Every value in this interval occurs already on the branch
$a\le-k/2$.
\end{proposition}

\begin{proof}
Write a proposed solution of $Cy=h$ in two blocks $(v,v')$.
The first equation again gives $v'=-Pv/w$. Now the second
equation gives
\begin{equation}\label{iv:forced}
 Mv=-w\mathbf 1_k.
\end{equation}
The matrix $M$ has rank one. Equation \eqref{iv:forced} implies
that its entire image is the span of $\mathbf 1_k$. Hence each
column of $M$ is constant down the column. Comparing any two
rows in a third column in \eqref{iv:entries} again gives
$b_i=b$ independent of $i$. Within column $j$ the diagonal entry
must equal the other entries. Thus $ba_j=w^2$ for every $j$.
This forces $b\ne0$ and gives $a_j=w^2/b=a$ independent of $j$.
The argument justifies the symmetry of the diagonal choices even
though averaging over label permutations might have increased rank.

Conversely define $D(a)=a^2+ka+w^2$. It is strictly positive
under the hypothesis on $w$. Formula \eqref{iv:scalar} yields the
following solution for $C(a)$.
\begin{equation}\label{iv:sol}
 v=-\frac{wa}{kD(a)}\mathbf 1_k,\qquad
 v'=\frac{a(a+k)}{kD(a)}\mathbf 1_k.
\end{equation}
Indeed $Mv=-w\mathbf 1_k$ since $M=(D(a)/a)J$, and
$Pv=-wv'$. In particular
\begin{equation}\label{iv:rational}
 \rho_h(C(a))=\frac{a(a+k)}{a(a+k)+w^2}.
\end{equation}
The value $a=-k$ is allowed. The upper block then kills
$\mathbf 1_k$, and the response is zero.

On the branch $a\le-k/2$, the scalar $z=a(a+k)$ ranges over
$[-k^2/4,\infty)$, which is its whole range even when all nonzero
real $a$ are admitted. Since $w^2>k^2/4$, the function
$z\mapsto z/(z+w^2)$ is strictly increasing throughout this range.
It takes the value $-k^2/(4w^2-k^2)$ at the lower endpoint and
has limit one at infinity, which it never attains.
\end{proof}

Here is a second description of the calculation. Decompose
$\mathbb R^k$ orthogonally into the constant line and its orthogonal
complement. The action of $C(a)$ becomes a direct sum with
$k-1$ identical summands
\[
 \begin{pmatrix}a&w\\w&w^2/a\end{pmatrix}
\]
and one further summand
\[
 \begin{pmatrix}a+k&w\\w&w^2/a+k\end{pmatrix}.
\]
Each repeated summand has rank one. The last summand has
determinant $kD(a)/a$ and contains the entire column $h$.
For $a<0$ and $|w|>k/2$ the repeated summands have one negative
eigenvalue each and the last summand has one eigenvalue of each
sign. Thus the interval is obtained with constant inertia,
one positive and $k$ negative eigenvalues, even across the point
where the response vanishes. Positive semidefinite completions
could not have this behavior. For such a matrix and $Cy=h\ne0$,
the equality $h^\top y=y^\top Cy$ would force strict positivity.

\subsection{A uniform six-row choice}

We state the version used in the reduction with numerical constants.
The interval $[-16,16]$ accommodates all inner products of two
vectors in $\mathbb R^4$ with entries of absolute value at most two.
All prescribed data in the next lemma are integers.

\begin{lemma}\label{iv:interval}
Set
\[
 B=\left(\begin{array}{ccc|ccc}
 0&1&1&2&0&0\\
 1&0&1&0&2&0\\
 1&1&0&0&0&2\\ \hline
 2&0&0&0&1&1\\
 0&2&0&1&0&1\\
 0&0&2&1&1&0
 \end{array}\right),
\]
\[
 h=(0,0,0,1,1,1)^\top,\qquad L=5,\qquad c=0.
\]
Then $b_{\mathbb R}(B)=4$. For every $\xi\in[-16,16]$ there is
a diagonal completion $B'$ of rank four, with no deletion, and
a column $y$ such that
\begin{equation}\label{iv:interface}
 B'y=Lh,\qquad (Lh)^\top y=c-\xi.
\end{equation}
One may require all entries of $B'$ to be bounded in absolute
value by $11$.
\end{lemma}

\begin{proof}
This is $B_3(2)$. Theorem~\ref{iv:family} and
Remark~\ref{iv:field} give its cost. The range from
Proposition~\ref{iv:range} is $[-9/7,1)$, which contains
$[-16/25,16/25]$ in its interior. Choose $\rho_h(C(a))=-\xi/25$.
For the entry bound, at $a=-12$ the response is $108/112$ and
at $a=-3/2$ it is $-9/7$. Hence we may take $a$ between these
values of the parameter. In this range the two diagonal entries
$1+a$ and $1+4/a$ have absolute value at most $11$. Take
$B'=C(a)$ and five times the vector in \eqref{iv:sol} as $y$.
Then $(5h)^\top y=25\rho_h(C(a))=-\xi$.
\end{proof}

The choice in the proof can be made continuously in the desired
entry. Explicitly, one may take
\begin{equation}\label{iv:inverse}
 a(\xi)=\frac{-3-\sqrt{9-16\xi/(25+\xi)}}{2}.
\end{equation}
Indeed \eqref{iv:rational} gives $a(a+3)=-4\xi/(25+\xi)$.
For the stated interval $25+\xi\ge9$, and the radicand is
decreasing with minimum $9-256/41>0$. Thus no branch choice
depending on an unknown witness is required. The reduction writes
only $B,h,L,c$. The entries in \eqref{iv:inverse} belong to
a completion whose existence is being tested. Evaluating the
radical is never a step of the reduction.

For a check on signs, let $p,q$ be distinct terminals. Set
$u=e_p+e_q$ in \eqref{iv:eliminate} and replace $h$ there by
$5h$. Start from a terminal matrix $D$ with $D_{pq}=0$. After
elimination the new terminal matrix is
\[
 D+\xi(e_p+e_q)(e_p+e_q)^\top.
\]
Thus the $pq$ entry is $\xi$ and both endpoint diagonals have
increased by $\xi$. The other entries are unchanged. In particular
the case $\xi=0$ requires no exception. At $a=-3$, the solution
has upper coordinates $5/6$ and lower coordinates zero. Eliminating
the full block still costs four. Trying to eliminate the upper
triangle first by an ordinary inverse would fail at precisely
this value.

\begin{corollary}\label{iv:box}
For each real $H>0$, choose a positive integer $L$ with $L^2>H$.
With the same $B,h$ and $c=0$, equations \eqref{iv:interface}
can be satisfied at rank four for all $\xi\in[-H,H]$. For the
given $B,h$ and $c=0$, the strict inequality $L^2>H$ is necessary
as well.
\end{corollary}

\begin{proof}
The full range for $\xi=-L^2\rho_h$ is
$(-L^2,9L^2/7]$ by Proposition~\ref{iv:range}. In particular
$-L^2$ is excluded even if no upper bound is put on the diagonal.
\end{proof}

This proves that $L=5$ is the smallest positive integer multiplier
for this choice of $B,h$ with zero terminal entry and a symmetric
interval of radius $16$. No minimality among other matrices or
other choices of the column is required.

\subsection{Stability under perturbing all prescribed entries}

The two different real costs in the six-row model persist under
small changes of the fifteen independent off-diagonal entries.
This gives explicit interior points for two typical ranks, in
the terminology of Bernstein, Blekherman and Sinn~\cite{ivBBS}
and Bernstein, Blekherman and Lee~\cite{ivBBL}. We include a
direct check because we need to distinguish exact completions
from limits of projected completions. The pattern of prescribed
entries in this discussion includes the prescribed zeros.

\begin{lemma}\label{iv:tangent}
Let $C$ be a symmetric matrix of rank $r$ over $\mathbb R$ or
$\mathbb C$. Suppose that the columns of $V$ are a basis of
$\ker C$. Write $v_i^\top$ for row $i$ of $V$. If the matrices
$v_i v_i^\top$ span the symmetric matrices of order $\dim\ker C$,
then every sufficiently small perturbation of the off-diagonal
entries of $C$ has a diagonal completion of rank $r$ near $C$.
\end{lemma}

\begin{proof}
After a simultaneous change of order of the coordinates write
\[
 C=\begin{pmatrix} A&E\\ E^\top&H\end{pmatrix}
\]
with $A$ invertible of order $r$. Indeed, one can choose $r$
coordinate vectors mapping to a basis modulo $\ker C$. The
bilinear form on the quotient is nondegenerate, so the Gram
matrix of the chosen vectors is invertible. The rank equation
near $C$ is exactly the vanishing of the symmetric matrix
$H-E^\top A^{-1}E$. By the product rule, its derivative in a
symmetric matrix direction $Z$ at $C$ is
\[
 W^\top ZW,\qquad W=\binom{-A^{-1}E}{I}.
\]
The columns of $W$ give another basis of the kernel. Hence,
up to an invertible congruence, the derivative in the diagonal
directions is the map
\[
 (d_i)_i\longmapsto \sum_i d_i v_i v_i^\top .
\]
Select a basis of the target among these images. Vary the
corresponding diagonals and leave the other diagonals fixed.
The implicit function theorem solves the rank equation locally
as a function of the off-diagonal entries. The principal minor
on $A$ stays nonzero on shrinking the neighborhood.
\end{proof}

\begin{proposition}\label{iv:open}
For real off-diagonal data in a neighborhood of $B_3(1)$,
both $b_{\mathbb R}$ and $b_{\mathbb C}$ equal three. In a
neighborhood of $B_3(2)$ the costs are four over $\mathbb R$
and three over $\mathbb C$. All these costs are attained
without deletions.
\end{proposition}

\begin{proof}
The cross matrix between upper rows and lower columns stays
invertible near either point. Deleting $j$ indices erases $j$
rows or columns in total from this cross matrix, so the cost is
always at least three.

For a root $a$ of $X^2+3X+w^2$ a kernel basis of the rank-three
completion $C(a)$ is given by the columns of
\[
 \binom{I_3}{-(aI_3+J_3)/w}.
\]
The outer products for the upper rows span the diagonal space.
Modulo this space, the outer products for the lower rows, in the
coordinate order $(23,13,12)$ and after multiplication by $w^2$,
have matrix
\[
 \begin{pmatrix}
 1&a+1&a+1\\
 a+1&1&a+1\\
 a+1&a+1&1
 \end{pmatrix}.
\]
Its determinant is $a^2(2a+3)$, which is nonzero for either
root at $w=1$ or $w=2$. Lemma~\ref{iv:tangent} now gives
completions of rank three over the reals at and near $w=1$,
and over the complex numbers at and near $w=2$, with all
off-diagonal entries free to vary in a neighborhood.

At $w=2$ use the real rank-four completion with $a=-3$.
By \eqref{iv:scalar} the upper parts of kernel vectors are
exactly the vectors of sum zero. Choose a kernel basis whose
upper parts are $e_1-e_3$ and $e_2-e_3$. The first three rows
of the basis matrix give the vectors $(1,0),(0,1),(-1,-1)$.
Their outer products already span the symmetric matrices of
order two. Lemma~\ref{iv:tangent} gives the real upper bound
of four throughout a neighborhood. The lower bound of four
persists by Proposition~\ref{fo:closure}, since the central
point has real cost four and the set of real data of cost at
most three is closed.
\end{proof}

\begin{corollary}\label{iv:sumgap}
For $m\ge1$ take $Q$ block diagonal with $m$ blocks, each chosen
arbitrarily in the second neighborhood of Proposition~\ref{iv:open}.
The two real border ranks of $F_Q$ are both $10m+2$, whereas over
$\mathbb C$ each Euclidean border rank is $9m+2$.
\end{corollary}

\begin{proof}
The real assertion follows from Corollary~\ref{fo:add} and
Theorem~\ref{fo:main} with $n=6m$. For complex Euclidean equality use Corollary~\ref{fo:complex} and the complex costs in Proposition~\ref{iv:open}, which add by the same block argument. For the complex upper bound one can also take the
direct sum of the rank-three completions. The no-deletion
calculation in Proposition~\ref{fo:upper} works with this complex
completion. Indeed symmetric bilinear forms over $\mathbb C$
admit diagonalization by congruence, the expansion of
Lemma~\ref{fo:jet} is polynomial in the forms, and complex weights
have cube roots. Its limit gives the stated upper bound, also
for border rank defined by Zariski closure.
\end{proof}

The neighborhoods in this corollary concern the individual
blocks. The off-block entries are fixed to be zero, and the
different blocks share the same two cubic variables $z,w$.
No additivity assertion about arbitrary tensor direct sums
is involved.

\section{A partial symmetric table in four dimensions}
\label{gr:partial}

This section starts the reduction.  We give the target statement for the
matrix part first.  For a symmetric matrix $Q$, write
\[
 a_{\mathbb R}(Q)=\min_D\operatorname{rank}(Q-D),
\]
where $D$ ranges over all real diagonal matrices of the same order.
Thus $b_{\mathbb R}(Q)\le a_{\mathbb R}(Q)$, since the former also
permits deleting indices at a cost of one apiece.  The inequality can
be strict.  For example the adjacency matrix of a star on at least
three vertices has deletion cost one.  Its ordinary completion rank is
two, because a real symmetric rank-one matrix cannot have nonzero
entries from the center to two leaves and a zero between those leaves.

We use the problem {\normalfont\scshape ETR-Inv} in the form of Abrahamsen, Adamaszek
and Miltzow~\cite[Definition~5 and Theorem~7 in the preprint]{gr:ETR}.
Its instances consist of a list of variables, each taking values in the
closed interval $[1/2,2]$, and a conjunction of equations of the forms
\begin{equation}\label{gr:inv}
 x=1,\qquad x+y=z,\qquad xy=1.
\end{equation}
The question is whether all the equations can hold simultaneously.
This problem is complete for the existential theory of the reals under
polynomial-time many-one reductions.  We allow several arguments in an
equation to designate the same variable.

\begin{theorem}\label{gr:main}
From an instance of {\normalfont\scshape ETR-Inv} with $v$ variables and $s$
equations one can construct, in deterministic polynomial time, a
simple graph with adjacency matrix $A$ of order
$N=O((1+v+s)^2)$ and an integer $K$ with the following properties.
\begin{enumerate}
\item For a feasible instance,
$a_{\mathbb R}(A)=b_{\mathbb R}(A)=K$.
\item For an infeasible instance, $b_{\mathbb R}(A)>K$.
\end{enumerate}
The graph is $2$-vertex-connected, is $3$-degenerate and has a proper
three-coloring. It has at most $5N/2$ edges. A coloring and a degeneracy
ordering may be supplied with the graph.
\end{theorem}

There are two issues in making the two costs agree on the yes side
while keeping both high on the no side. First we must obtain real
variables from a symmetric rank test in which the signature is
unconstrained. Then we must keep these variables recognizable when
only diagonal entries remain free and even the indices carrying the
variables may be deleted. We address the signature issue in this
section. The next section handles missing off-diagonal entries and
deletions, and the final step replaces every signed weight by an
unweighted graph.

The distinction between prescribed and forced signature is relevant
to the relation with positive semidefinite completion. For example,
Tun\c{c}el, Vavasis and Xu~\cite{gr:TVX} study low-rank decompositions
in which one term is positive semidefinite and the other is diagonal.
Our intermediate test forces a positive definite space of dimension
four by the prescribed entries. Subsequent enlargements need no such
positivity, and soundness must cover indefinite completions.

\subsection{Forcing a metric by off-diagonal data}

A partial symmetric table consists of a finite set of indices, some
unordered pairs of distinct indices, and one prescribed real value per
such pair. All diagonal entries and all unspecified pairs are free. In
particular a prescribed zero is a constraint. A completion is an ordinary
real symmetric matrix agreeing with all prescribed values in both
orders. A Gram representation in a real vector space with symmetric
bilinear form assigns one vector to each index and records the pairings
of those vectors.

\begin{lemma}\label{gr:anchors}
For $k\ge 1$ take three disjoint lists of $k$ indices, written
$A_i,B_i,C_i$ for $1\le i\le k$. Prescribe the identity matrix between
each two different lists. Every real symmetric completion of rank at
most $k$, even in a larger table containing these prescriptions, has
rank exactly $k$. It is a Euclidean Gram matrix in dimension $k$, and
in suitable orthonormal coordinates all three lists are the same ordered
standard basis.
\end{lemma}

\begin{proof}
One cross block already has rank $k$. By real congruence
diagonalization a symmetric matrix of rank $k$ has a Gram
representation in a nondegenerate symmetric $k$-space. Indeed one
may use the $k$ nonzero diagonal entries of a diagonalization as the
matrix of the form and use the corresponding rows of the change of
basis matrix to recover the vectors.

Denote vectors by the same letters as their indices. Pairing a
putative dependence among the $A_i$ with all $B_j$ makes every
coefficient vanish. Hence the $A_i$ are a basis. The linear map
taking a vector to its list of pairings with the $A_i$ is an
isomorphism. Both $B_j$ and $C_j$ map to the $j$th coordinate vector,
so $B_j=C_j$. The pairings between the last two lists now say that
the $B_j$ are an orthonormal basis. In particular the form is
positive definite. Pairing the $A_i$ with this basis shows $A_i=B_i$
as well.
\end{proof}

With just the first two lists a basis and its dual would have
the required pairings for any nondegenerate form. The third list
forces the metric without using a single diagonal prescription.
It follows that any coordinate of a fresh vector can be fixed by
one entry against the first list. In the rest of this section we use
$k=4$ and write $e_1,\ldots,e_4$ for the standard basis.

\subsection{Storing a scalar and copying it to any of three coordinates}

We describe the prescriptions by naming vectors and pairing them.
The vector names specify distinct indices even when the assigned
vectors coincide. When a coordinate shown is constant, we prescribe
the corresponding entry against the first anchor list. When a
coordinate is a variable, the following pairing rule replaces a
coordinate prescription.

Introduce two fixed vectors
\[
 d_1=e_1-e_2,\qquad d_2=e_2-e_3.
\]
For each scalar symbol $x$ use one index $p_x$. Give it fourth
coordinate $-1$ and prescribe its pairings with $d_1,d_2$ to be
zero. In every representation supplied by Lemma~\ref{gr:anchors}
there is therefore a real number, denoted by the same letter $x$,
such that
\[
 p_x=(x,x,x,-1).
\]
For $j=1,2,3$ add $q_{x,j}$ with first three coordinates those of
$e_j$, leaving the fourth free. Prescribe its pairing with $p_x$ to
be zero. Writing the fourth coordinate as $a$ gives $x-a=0$, whence
\[
 q_{x,j}=e_j+x e_4.
\]
In a fresh vector $v$ with fourth coordinate $-1$ the condition
$\langle v,q_{x,j}\rangle=0$ now forces $v_j=x$. The same scalar can
occur in several positions of $v$, since these use different indices
$q_{x,j}$. It can also occur in arbitrarily many different vectors
without requiring any further copies of $p_x$.

These equalities are reversible. Assigning arbitrary real values to
the scalar symbols defines all the $p_x$ and $q_{x,j}$ and permits
every specified occurrence of a symbol in a fresh vector. No choice of
a diagonal entry has been used to transport a scalar.

\subsection{The tests and the interval bounds}

Introduce a fixed vector $d_3=(1,1,-1,0)$. To impose $x=1$
use a fresh vector $(x,0,0,-1)$ with the first coordinate read by
the copying rule and also prescribe its pairing with $A_1$ to be
one. The two prescriptions involve different pairs. To impose
$x+y=z$ pair $(x,y,z,-1)$ with $d_3$ to zero. To impose $xy=1$
prescribe the pairing of $(x,0,0,-1)$ and $(y,0,0,-1)$ to be two.
The last pairing equals $xy+1$. The two indices remain distinct even
for $x=y$.

For each original variable $x$ introduce two supplementary scalar
symbols $t_x,u_x$, each with the same four storage indices as above.
Use four fresh indices, paired in two groups as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
First vector & Second vector & Prescribed pairing\\
\midrule
$(t_x,x,0,-1)$ & $(t_x,-1,0,-1)$ & $1/2$\\
$(u_x,x,0,-1)$ & $(u_x,1,0,-1)$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
Taking dot products gives exactly
\begin{equation}\label{gr:range}
 t_x^2=x-\tfrac12,\qquad u_x^2=2-x.
\end{equation}
Thus the supplementary variables require no further range tests.
At the left endpoint we may use $t_x=0$, and at the right endpoint
$u_x=0$. In particular no division by either supplementary value
enters the construction.

Finally adjoin a single index $o$ with no prescribed pairings. Its
purpose is to ensure connectivity in the graph construction. On a
feasible instance assign it the zero vector.

\begin{proposition}\label{gr:table}
There is a partial symmetric table $\mathcal P$ with $p$ indices,
where
\[
 p\le 16+16v+2s,
\]
using only prescriptions in
$\{-1,0,1/2,1,2,3\}$, such that the following are equivalent.
\begin{enumerate}
\item The input is feasible.
\item $\mathcal P$ has a Euclidean Gram completion in dimension four
with every matrix entry in $[-16,16]$.
\item $\mathcal P$ has a real symmetric completion of rank at most
four.
\end{enumerate}
Every completion in the third assertion has rank four.
\end{proposition}

\begin{proof}
For a feasible input take the standard basis three times, use the
fixed vectors above and solve \eqref{gr:range} by either choice of
square roots. Both supplementary symbols have absolute value at most
$\sqrt{3/2}$. All coordinates of all chosen vectors have absolute
value at most two. A pairing in four dimensions is therefore at most
sixteen in absolute value, including a self-pairing. Every prescribed
entry agrees by construction.

The second condition implies the third. Given the third condition,
Lemma~\ref{gr:anchors} forces the standard Euclidean representation,
so the storage and copying identities recover the scalar values.
The tested pairings imply the equations \eqref{gr:inv}, and
\eqref{gr:range} places every original variable in the required
interval. No estimate on the entries of the given completion is
needed in this direction.

For the size count, the anchors, $d_1,d_2,d_3$ and $o$ use sixteen
indices. Each original variable and its two supplementary symbols use
twelve storage indices, with four further indices for the range
tests. Each input equation uses at most two indices. The constants
listed in the statement account for the prescribed anchor coordinates,
the cross identities and all tested pairings.
\end{proof}

\begin{example}\label{gr:check}
Consider $x+x=y$, $xy=1$. The solution is
$x=1/\sqrt{2}$, $y=\sqrt{2}$. The two occurrences of $x$ in the
addition vector are read against $q_{x,1}$ and $q_{x,2}$. Its pairing
with $d_3$ vanishes, and the multiplication pairing equals two. This
example requires an irrational entry in any rank-four completion,
since $x$ occurs as the pairing of $p_x$ with $A_1$. It shows why a
bound on the size of the entries is useful even when there is no
rational completion of the required rank. If we include $y=1$
instead of $xy=1$, then $x=1/2$ and the first supplementary symbol
vanishes. The same prescriptions work unchanged.
\end{example}

\section{From partial tables to diagonal freedom}
\label{gr:elimination}

We next replace each unspecified pair of distinct indices by a fixed
matrix from Lemma~\ref{iv:interval}. A completion of minimal cost in
that lemma allows us to choose the effective entry anywhere on the
required interval. In a putative solution of the enlarged problem,
however, an individual matrix may be completed at a higher rank,
some of its indices may disappear, and its coupling to the rest of
the matrix need not lie in its image. The proof below handles all
three possibilities at once.

\subsection{Elimination with a singular internal matrix}

For a symmetric matrix $A$ choose a symmetric matrix $G$ such that
\[
 AGA=A,\qquad GAG=G.
\]
Such a choice is available by congruence. In detail, write
\[
 A=P^{\mathsf T}
 \begin{pmatrix}D&0\\0&0\end{pmatrix}P,\qquad
 G=P^{-1}\begin{pmatrix}D^{-1}&0\\0&0\end{pmatrix}P^{-\mathsf T}
\]
with $D$ nonsingular. Empty matrices are allowed. If $A$ is a
direct sum we can make the choice within each summand.

\begin{lemma}\label{gr:elim}
Suppose $A,C$ are real symmetric matrices and $H$ is a real matrix
of the appropriate size. Put
\[
 M=\begin{pmatrix}A&H\\H^{\mathsf T}&C\end{pmatrix},
 \quad C'=C-H^{\mathsf T}GH,\quad J=(I-AG)H,\quad
 U=\ker J.
\]
Write $C'|_U$ for the matrix of the bilinear form restricted to $U$
in any basis of $U$. Then
\begin{align}
 \operatorname{rank}M &=
 \operatorname{rank}A+2\operatorname{rank}J+
 \operatorname{rank}(C'|_U), \label{gr:elimexact}\\
 \operatorname{rank}M &\ge
 \operatorname{rank}A+\operatorname{rank}C'. \label{gr:eliminequality}
\end{align}
If $H=AY$, then $J=0$ and the correction
$H^{\mathsf T}GH=H^{\mathsf T}Y$ is independent of the choice of $Y$.
\end{lemma}

\begin{proof}
Multiplying on the right by
$\left(\begin{smallmatrix}I&-GH\\0&I\end{smallmatrix}\right)$
and on the left by its transpose gives
\[
 \begin{pmatrix}A&J\\J^{\mathsf T}&C'\end{pmatrix}.
\]
Here the term $H^{\mathsf T}GAGH$ cancels one of the two negative
terms in the lower right block. In the displayed coordinates for
$A,G$, the rows of $P^{-\mathsf T}J$ corresponding to $D$ vanish.
Split off $D$. In the remaining block the upper left part is zero
and the coupling has rank $j=\operatorname{rank}J$. By changes of
basis on the two sets of coordinates this coupling is an identity
block of size $j$ padded with zeros. The last terminal coordinates
form a basis of $U$. Apart from zero rows and columns the remaining
matrix takes the form
\[
 \begin{pmatrix}
 0&I_j&0\\
 I_j&C_{11}&C_{12}\\
 0&C_{12}^{\mathsf T}&C_{22}
 \end{pmatrix},
 \qquad C_{22}=C'|_U .
\]
The inverse of its leading block is
$\left(\begin{smallmatrix}-C_{11}&I_j\\I_j&0\end{smallmatrix}\right)$,
so its Schur correction to $C_{22}$ is zero. This proves
\eqref{gr:elimexact}. Restoring $j$ rows and $j$ columns to a
restriction of $C'$ can increase rank by at most $2j$. This proves
\eqref{gr:eliminequality}. For the last assertion use $AGA=A$ and
$H=AY$.
\end{proof}

\subsection{A general substitution statement}

We state the substitution for an arbitrary partial table $\mathcal P$
on $p$ indices. Suppose there are a fixed symmetric matrix $B$ of
order $d$, a column $a$, a real number $c$, a set $I$ of permitted
values and a nonnegative integer $b$ with the following properties.
\begin{enumerate}
\item $b_{\mathbb R}(B)=b$.
\item For each $\xi\in I$ one can choose a diagonal change $B_\xi$
of $B$ with rank exactly $b$ and a column $y_\xi$ such that
\begin{equation}\label{gr:response}
 B_\xi y_\xi=a,\qquad a^{\mathsf T}y_\xi=c-\xi.
\end{equation}
\end{enumerate}
There is no condition on values that may occur at other completions
of $B$. Only the displayed existence statement is needed.

Fix a target rank $k\ge 1$. For each original index create $k+1$
distinct copies, called terminals, so there are $T=(k+1)p$ terminals.
For distinct original indices with a prescribed pairing, prescribe
that value between every copy of the first and every copy of the
second. All other unordered pairs of distinct terminals are called
missing. In particular the pairs formed from copies of a common
original index are missing. Let $\mathcal M$ be the set of missing
pairs and $m=|\mathcal M|$. If there were $u$ unspecified pairs of
distinct original indices, then
\begin{equation}\label{gr:mcount}
 m=p\binom{k+1}{2}+(k+1)^2u .
\end{equation}

For each $\{i,j\}\in\mathcal M$ take $d$ new internal indices
supporting their own copy of $B$. Set both coupling columns from this
copy to terminals $i,j$ equal to $a$ and all its other coupling
columns to zero. Between terminals $i,j$ set the entry $c$.
Entries between distinct internal copies are zero. Together with
the already prescribed terminal pairs these prescriptions specify
all off-diagonal entries of a matrix $Q$ of order $T+dm$. Set its
diagonal to zero as a convention.

\begin{proposition}\label{gr:substitution}
The preceding construction has the following properties.
\begin{enumerate}
\item If $\mathcal P$ has a completion of rank at most $k$ whose
unspecified entries, including diagonal entries, lie in $I$, then
$a_{\mathbb R}(Q)\le bm+k$.
\item If $b_{\mathbb R}(Q)\le bm+k$, then $\mathcal P$ has a
completion of rank at most $b_{\mathbb R}(Q)-bm$, with no restriction
on the values of its unspecified entries.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $P$ be the completion in the first assertion. Repeat its rows and
columns according to the terminal copies, obtaining a terminal matrix
$\widehat P$. Repetition preserves rank since the old matrix is a
submatrix and no new independent rows or columns have been added.

For each missing pair $\{i,j\}$ put $\xi=\widehat P_{ij}$ and use
$B_\xi$ as the completed internal block there. This is possible also
when $i,j$ are copies of the same original index, which explains the
diagonal condition on $P$. Let $A$ be the direct sum of the completed
blocks. With $w_{ij}$ the sum of the two terminal coordinate vectors,
the corresponding block of the coupling $H$ is
$a w_{ij}^{\mathsf T}$. Equation~\eqref{gr:response} shows that its
columns are in the image of the block. The correction to the terminal
matrix contributed by this summand in Lemma~\ref{gr:elim} is
\begin{equation}\label{gr:rankonecorrection}
 (c-\xi)w_{ij}w_{ij}^{\mathsf T}.
\end{equation}
Thus the corrected off-diagonal entry is $c-(c-\xi)=\xi$.
No other off-diagonal entry is changed by that summand. Choose the
terminal diagonals to equal the corresponding entries of $\widehat P$
plus the diagonal of the sum of \eqref{gr:rankonecorrection} over the
missing pairs. The corrected matrix is exactly $\widehat P$. By
\eqref{gr:elimexact} the full matrix has rank
$bm+\operatorname{rank}P$. No index was deleted.

Conversely take a minimizing choice of deletions and diagonals. Write
$j$ for the number of deleted terminals, $j_e$ for the number
of deleted internal indices in the block of $e\in\mathcal M$,
and $A_e$ for its retained completed block. Write the whole retained
matrix as in Lemma~\ref{gr:elim}, with $A=\bigoplus_e A_e$.
Choose $G$ as a direct sum of inverses on nonsingular parts. For
each $e$, the quantity
\[
 \delta_e=j_e+\operatorname{rank} A_e-b
\]
is nonnegative by the minimum cost property of $B$. Insert the exact
rank identity into the total cost to get
\begin{equation}\label{gr:budget}
 b_{\mathbb R}(Q)-bm
   =j+\sum_e\delta_e+2\operatorname{rank}J+
     \operatorname{rank}(C'|_{\ker J}).
\end{equation}
In particular $j\le k$. Moreover \eqref{gr:eliminequality} yields
\[
 \operatorname{rank}C'\le b_{\mathbb R}(Q)-bm-j-\sum_e\delta_e.
\]
Each block of $H$ has nonzero columns only at the surviving endpoints
of its missing pair. Hence the correction $H^{\mathsf T}GH$ is a sum
of matrices supported on individual missing pairs and their diagonals.
Every prescribed off-diagonal entry in the surviving table is unchanged.
The blockwise choice of $G$ is important for this assertion.

Since at most $k$ of the terminals disappeared, at least one copy
of every index survives. Take one such copy for each index. Their
principal submatrix of $C'$ gives the required completion. In
particular there was no need to infer that different copies had
identical vectors.
\end{proof}

\begin{corollary}\label{gr:tight}
For the table in Proposition~\ref{gr:table}, use $k=b=4$, $d=6$,
$I=[-16,16]$ and $a=Lh$ from Lemma~\ref{iv:interval}. Then
\[
 b_{\mathbb R}(Q)\ge 4m+4,
\]
with equality exactly on feasible inputs. On such inputs
$a_{\mathbb R}(Q)=4m+4$ as well. Any minimizing choice in the
deletion problem on a feasible input keeps every terminal, and
every internal block attains its own minimum cost.
\end{corollary}

\begin{proof}
If the cost is at most $4m+4$, the recovered table completion
has rank at most four. It must have rank exactly four by the cross
identity among the anchors. Thus $\operatorname{rank}C'\ge4$, forcing
$j+\sum_e\delta_e=0$. The remaining conclusions follow from the two
directions of Proposition~\ref{gr:substitution}.
\end{proof}

For example, if a proposed solution at this threshold discards one
anchor terminal and uses a block that exceeds its own minimum cost
by one, then the rank available for $C'$ is at most two. At least one
copy of each anchor remains and the identity cross block still has
rank four. This contradiction uses the rank of the corrected terminal
matrix, even if the internal couplings fail the image condition.

\section{Replacing integer weights by a sparse simple graph}
\label{gr:binary}

Multiplication by a nonzero scalar preserves both costs, by scaling
every chosen diagonal entry and leaving all deletions unchanged.
In particular the matrix in Corollary~\ref{gr:tight} can be made
integral by clearing a fixed denominator. We now give an exact
replacement for an integer unit of off-diagonal weight. The use of
two new indices per replacement is relevant both to the edge count
and to the degeneracy bound.

\subsection{A replacement preserving both optima}

Let $p,q$ denote distinct indices and put $w=e_p+e_q$. Write
$u=(1,1)^{\mathsf T}$. Let $\sigma\in\{-1,1\}$ and let $R$ be an
arbitrary symmetric matrix on the original indices. Define $Q$ to
agree with $R$ except that its entry at $pq$ and $qp$ is
$R_{pq}-\sigma$. Introduce two more indices and set
\begin{equation}\label{gr:pairmat}
 \widehat R=
 \begin{pmatrix}
  A_0&uw^{\mathsf T}\\
  wu^{\mathsf T}&R
 \end{pmatrix},
 \qquad
 A_0=\begin{pmatrix}0&\sigma\\ \sigma&0\end{pmatrix}.
\end{equation}
All four new entries joining the added pair to the original indices
are positive units, for either sign of $\sigma$.

\begin{lemma}\label{gr:pair}
The replacement \eqref{gr:pairmat} satisfies
\[
 a_{\mathbb R}(\widehat R)=1+a_{\mathbb R}(Q),
 \qquad b_{\mathbb R}(\widehat R)=1+b_{\mathbb R}(Q).
\]
The equalities hold even if one prescribes in advance exactly which
original indices are to be deleted, with the corresponding change to
the optimization domains.
\end{lemma}

\begin{proof}
Fix the deletions of original indices, omitting their common cost
from the comparison. In the proof $w$ denotes its own restriction
to the retained indices. Complete the new pair to
$A=\sigma uu^{\mathsf T}$. This has rank one, and $A(\sigma e_1)=u$.
Eliminating it subtracts $\sigma ww^{\mathsf T}$ from the completed
original block. This gives precisely the required off-diagonal
entries, and any changes on the diagonal are free. Thus every
completion on the retained original indices for $Q$ lifts at a cost
of one, with both new indices retained.

Conversely, delete $j$ of the two added indices in any proposed
completion of $\widehat R$. Write $A$ for their remaining completed
block, $u$ for the remaining column of ones and $C$ for the completed
block on the retained original indices. Set
\[
 M=\begin{pmatrix}A&uw^{\mathsf T}\\wu^{\mathsf T}&C\end{pmatrix},
 \qquad d=j+\operatorname{rank}A .
\]
We have $d\ge1$, since the off-diagonal entry of an intact pair is
nonzero. It suffices to prove
\begin{equation}\label{gr:compare}
 j+\operatorname{rank}M\ \ge\
 1+\operatorname{rank}(C-\sigma ww^{\mathsf T}).
\end{equation}
Indeed the matrix on the right is a completion for $Q$. If $w=0$,
the assertion follows by block additivity. Suppose $w\ne0$.

First assume $u$ belongs to the image of $A$. Choose $y$ with
$Ay=u$. By Lemma~\ref{gr:elim},
\[
 \operatorname{rank}M=\operatorname{rank}A+
 \operatorname{rank}(C-\beta ww^{\mathsf T}),
 \qquad \beta=u^{\mathsf T}y .
\]
If $d\ge2$, the two corrected matrices differ by rank at most one,
which proves \eqref{gr:compare}. If $d=1$, then $j=1$ would give
$A=(0)$ and $u=(1)$, contrary to the image condition. Hence the
pair is intact and $A$ has rank one with image spanned by $u$.
Symmetry and the prescribed entry force $A=\sigma uu^{\mathsf T}$.
This gives $\beta=\sigma$ and proves the desired inequality.

Finally assume $u$ lies outside the image of $A$. The residual
coupling $J$ in Lemma~\ref{gr:elim} then has rank one with kernel
$U=\ker w^{\mathsf T}$. Every correction proportional to
$ww^{\mathsf T}$ vanishes on $U$. Formula~\eqref{gr:elimexact}
therefore gives
\[
 \operatorname{rank}M=\operatorname{rank}A+2+
 \operatorname{rank}(C|_U).
\]
In a basis extending a basis of $U$, adjoining the last row and
column to $C|_U$ recovers $C-\sigma ww^{\mathsf T}$ in that basis
with a rank increase of at most two. This proves \eqref{gr:compare}
also in the last case. The lower bound holds with or without
permission to delete new indices, and the upper bound uses no such
deletions. Minimizing proves both claims.
\end{proof}

\begin{example}
Start with two vertices with one positive edge. To erase that
edge, take $R_{pq}=0$ and $\sigma=-1$. There is now a negative edge
between the two added vertices. Apply the replacement once more,
with those vertices as endpoints, $R_{pq}=0$ in the new indexing
and $\sigma=1$. The resulting graph has three layers of two vertices
each, with all four edges between successive layers and one edge
in the final layer. Both costs started at one and are now three.
In particular a negative intermediate entry serves to implement
a positive interaction, despite the subtraction in elimination.
\end{example}

\subsection{Eliminating all weights}

For an integral symmetric matrix $W$ of order $n$, let
\[
 g_1=\sum_{p<q}|W_{pq}|,\qquad
 g_2=\sum_{p<q}\max(W_{pq},0),\qquad g=g_1+g_2.
\]
Diagonal entries have no effect and are set to zero. In the first
round, at each nonzero pair of weight $t$, apply
Lemma~\ref{gr:pair} $|t|$ times, each time increasing the entry
by $\sigma=-\operatorname{sgn}(t)$ toward zero. Use fresh indices
at every step. At the end of this round every original pair has
entry zero. There are $g_1$ new pairs carrying signed unit weights,
of which exactly $g_2$ carry a negative unit. In the second round
apply the lemma with $\sigma=1$ to each such negative pair,
erasing its negative entry. All other entries remain unchanged.

\begin{proposition}\label{gr:compiler}
The result is the adjacency matrix $A$ of a simple graph on
$N=n+2g$ vertices with $5g-g_2$ edges. It satisfies
\[
 a_{\mathbb R}(A)=g+a_{\mathbb R}(W),\qquad
 b_{\mathbb R}(A)=g+b_{\mathbb R}(W).
\]
The graph is three-colorable and $3$-degenerate. If the support
graph of $W$ is $2$-vertex-connected, so is the output graph.
\end{proposition}

\begin{proof}
Every added pair introduces four edges to previously present
vertices. Its internal edge survives except at the $g_2$ pairs
processed in round two. Freshness of the indices prevents coincidences.
This proves the count, and Lemma~\ref{gr:pair} gives the cost
identities by induction.

Color the independent set of original vertices with color one.
Give the endpoints of a surviving first-round internal edge colors
two and three. Give the two vertices of each erased first-round
pair color two, and the pair added above them colors one and three.
These assignments respect every edge just counted. For degeneracy,
remove the second-round vertices first. Each sees at most its mate
and two earlier-round vertices. Next remove the first-round
vertices, which now satisfy the same bound. The original vertices
that remain are isolated.

For the last assertion consider a single replacement. If neither
original endpoint has been removed, the old edge is still available
as a path through either added vertex, at least one of which survives
any single deletion. If an original endpoint has been removed, the
connected graph on the other original vertices still has all its
old edges. In every case each surviving added vertex is adjacent to
at least one surviving endpoint. This proves preservation of
connectivity after any one deletion, and the same reasoning with no
deletion proves connectivity itself. Apply this argument successively
to the support graphs.
\end{proof}

\subsection{Size and connectivity of the complete construction}

\begin{proof}[Proof of Theorem~\ref{gr:main}]
Construct the table of Proposition~\ref{gr:table} and apply
Corollary~\ref{gr:tight}. For $p$ original indices and $u$
unspecified pairs of distinct indices we obtain
\[
 T=5p,\qquad m=10p+25u,\qquad n=T+6m .
\]
Here $n$ is the order of $Q$. The matrix $W=2Q$ has entries in
$\{-2,0,1,2,4,6,10\}$. To count the replacements exactly, let
$U$ be the sum of the absolute values of all prescriptions on
unordered pairs of the original table, and $V$ the sum of their
positive parts. Replication and doubling contribute $50U$ to
$g_1$ and $50V$ to $g_2$. For each missing pair the doubled
internal block has six edges of weight two and three of weight
four. Its two coupling columns have three entries of weight ten
each. The direct terminal entry is zero. Thus this part contributes
$12+12+60=84$ per missing pair to both sums. We obtain
\begin{align*}
 g_1&=84m+50U,& g_2&=84m+50V,\\
 N&=5p+6m+2(g_1+g_2),& K&=4m+4+g_1+g_2 .
\end{align*}
By Proposition~\ref{gr:compiler} the two costs of the output
adjacency matrix are exactly the two costs of $Q$ increased by
$g_1+g_2$. Corollary~\ref{gr:tight} therefore gives the claimed
distinction at $K$. The number of edges is at most $5N/2$.

It remains to check vertex connectivity before applying the final
assertion of Proposition~\ref{gr:compiler}. Consider the graph on
terminals whose edges are the \emph{missing} pairs. All five copies
of the unconstrained index $o$ are universal vertices in this graph,
so it remains connected on deleting any one terminal. In the support
of $W$ every missing pair has three paths of length two through
distinct internal indices of its own block. Thus even after deletion
of any single index, all surviving terminals belong to one component.
The internal support of each block consists of two triangles joined
by a matching. It remains connected after any one vertex deletion,
and the surviving block still touches at least one surviving terminal.
This proves $2$-vertex-connectivity.

Finally $m\le\binom{5p}{2}$ and $V\le U\le3\binom p2$. All
quantities written above are bounded by $O(p^2)$, and
$p\le16+16v+2s$. The entries used in each replacement are bounded
integers. The construction can enumerate each pair and its associated
vertices and edges in polynomial time. Writing even the full adjacency
matrix remains polynomial in the input length. No entry of an unknown
completion has to be computed.
\end{proof}

The equalities for the two costs give a second use of the same
construction. In the absence of deletions one obtains the decision
problem for the least rank of a real symmetric matrix with fixed
zero or unit entries off the diagonal. The graph restrictions
survive in this version as well.

\begin{corollary}\label{gr:both}
On the class of graphs in Theorem~\ref{gr:main}, each of
$a_{\mathbb R}(A)\le K$ and $b_{\mathbb R}(A)\le K$ is complete
for the existential theory of the reals.
\end{corollary}

\begin{proof}
Hardness follows from Theorem~\ref{gr:main} and
$a_{\mathbb R}(A)\ge b_{\mathbb R}(A)$. For membership it suffices
to treat $0\le K\le N$. Use a real diagonal matrix $D$ and
indicator variables $s_i$ satisfying $s_i^2=s_i$, with
$S=\operatorname{diag}(s_i)$. For each $j=0,\ldots,K$, impose
\[
 \sum_i(1-s_i)=j,\qquad S(A-D)S=XY^{\mathsf T}
\]
with real $N$ by $(K-j)$ matrices $X,Y$, interpreting a product
of width zero as zero. Take the disjunction over $j$ for the
deletion problem and only $j=0$ for the ordinary problem. The left
side of the second equation is the retained principal matrix padded
by zero rows and columns. Its rank is at most $K-j$ exactly when
the indicated factorization exists. This is an existential formula
of polynomial length.
\end{proof}

\section{Fields of definition of optimal witnesses}\label{gr:field}

Algebraic universality results for completion and exact tensor
rank make it natural to track the fields of solutions
\cite{litSh,litSS}. Here all input entries in the final graph are
zero or one. We ask how much arithmetic a witness to the optimal
cost requires when the diagonal is free and deletions are allowed.

Let $E\subseteq\mathbb R$ be a subfield. An $E$-witness for the
deletion cost consists of a set of deleted indices together with a
completion over $E$ of the surviving diagonal. For the ordinary cost
we require the deletion set to be empty. We say a real plane of any
dimension is defined over $E$ if it has a basis in $E^N$.
Ranks of matrices over $E$ are unchanged on passage to the reals,
by the minor criterion. Optimality always means optimality over
the reals.

\begin{lemma}\label{gr:fieldplane}
For a rational symmetric matrix $A$ of order $N$, there is an
optimal $E$-witness for the deletion cost if and only if a plane of
maximum dimension satisfying \eqref{fo:wedges} for $A$ is defined
over $E$.
\end{lemma}

\begin{proof}
Given an optimal witness, solve the homogeneous equations of its
completed principal matrix over $E$. Pad the kernel with zeros at
the deleted coordinates. Its real span has dimension
$N-b_{\mathbb R}(A)$ and satisfies \eqref{fo:wedges}, so
Lemma~\ref{fo:plane} proves maximality.

Conversely take a basis with coordinates in $E$ for a maximum
plane $U$. Delete each coordinate that vanishes on the entire basis.
At each remaining coordinate $i$ select a basis vector $v$ with
$v_i\ne0$ and set
\[
 d_i=\frac{(Av)_i}{v_i}\in E.
\]
Equation~\eqref{fo:wedges} gives $(Ay)_i=d_i y_i$ for all $y\in U$.
Thus the plane, restricted to the surviving coordinates, lies in
the kernel of the corresponding principal matrix after subtracting
the diagonal of the $d_i$. Restriction is injective on $U$. The
resulting cost is at most $N-\dim U=b_{\mathbb R}(A)$ and hence
optimal.
\end{proof}

\subsection{Recovering scalar values over the field of the witness}

We extend the input language of \eqref{gr:inv} by allowing
$x=2$ and $xy=z$ with the same interval bounds. In the first case
change the prescribed value against $A_1$ in the unit test to two.
In the second case use two fresh vectors
\[
 (x,z,0,-1),\qquad (y,-1,0,-1)
\]
with prescribed pairing one. The copying rule applies without
change, and the pairing is $xy-z+1$. Thus the size bound, the
alphabet and the magnitude bound in Proposition~\ref{gr:table}
are unchanged. Theorem~\ref{gr:main} applies verbatim to the
extended language.

\begin{proposition}\label{gr:fields}
Let $A,K$ be the output for such a system.
\begin{enumerate}
\item An $E$-witness of cost at most $K$, even permitting deletions,
gives a solution of the scalar system in $E$.
\item From a solution in $E$ one obtains a completion of rank $K$
with no deletions over a field obtained from $E$ by finitely many
adjunctions of square roots of positive elements. At most $2v+m$
such adjunctions suffice, with $v$ the number of variables and $m$
as in \eqref{gr:mcount}.
\end{enumerate}
In particular over a subfield closed under positive square roots the
two existence questions are equivalent, for either cost.
\end{proposition}

\begin{proof}
For the first assertion undo the replacements in reverse order.
At each stage \eqref{gr:compare} exhibits a specific witness on the
old indices, with matrix $C-\sigma ww^{\mathsf T}$ and cost at
least one less than before. This matrix is defined over $E$. Undo
the doubling by division by two. The resulting witness has cost
at most $4m+4$ and is optimal by Corollary~\ref{gr:tight}.

In Proposition~\ref{gr:substitution} one can choose $G$ over $E$
block by block. Indeed, a basis of each kernel and a complementary
basis can be obtained by row operations over $E$, and the form on
the complement is nonsingular. The corrected matrix $C'$ is
therefore over $E$. Taking one surviving terminal per original
index gives a completion of the partial table over $E$ of rank
four. Although the proof of Lemma~\ref{gr:anchors} used real Gram
coordinates, in its normalized coordinates every component of a
vector is precisely its pairing with the corresponding first-list
anchor. In particular the value of $x$ is the entry at $(p_x,A_1)$
of the recovered completion. All extracted values belong to $E$.
The scalar tests and the interval equations hold over this
subfield.

For the second assertion first adjoin the square roots in
\eqref{gr:range} for every variable, skipping zeros. The resulting
Gram matrix uses only field operations. Each missing pair then
requires at most one further square root, by
\eqref{iv:inverse} and \eqref{iv:sol}. The terminal diagonal
adjustments use only additions and subtractions. The doubling and
the upper-bound construction of Lemma~\ref{gr:pair} introduce
no further extensions. This gives a completion of the claimed
rank on all indices.
\end{proof}

\subsection{An odd degree that cannot be avoided}

\begin{theorem}\label{gr:large}
For every integer $\ell\ge1$ there is a graph satisfying all
restrictions of Theorem~\ref{gr:main} of order $N=O(\ell^2)$
such that $a_{\mathbb R}(A)=b_{\mathbb R}(A)$ and each of the
following objects, if defined over a real subfield $E$, forces
$2^{1/3^\ell}\in E$.
\begin{enumerate}
\item An optimal diagonal completion without deletions.
\item An optimal witness with deletions allowed.
\item A plane of maximum dimension satisfying \eqref{fo:wedges}.
\end{enumerate}
All three can be defined over one real number field of degree
$3^\ell 2^d$ for some nonnegative integer $d$. In particular the
least possible odd part of the degree of a number field of
definition for each object is exactly $3^\ell$.
\end{theorem}

\begin{proof}
Use $x_0,\ldots,x_\ell$ and $y_0,\ldots,y_{\ell-1}$ with the
equations
\[
 x_ix_i=y_i,\qquad y_ix_i=x_{i+1}\quad(0\le i<\ell),
 \qquad x_\ell=2 .
\]
Solving backwards gives $x_i=2^{1/3^{\ell-i}}$. Each $x_i$ and
each $y_i$ lies in $[1,2]$, since $y_i=x_{i+1}^{2/3}$.
Consequently there is a unique solution, and all its entries lie
in $E_0=\mathbb Q(2^{1/3^\ell})$. The system has $2\ell+1$
variables and $2\ell+1$ equations. Theorem~\ref{gr:main} gives the
order bound and equality of the optima. Proposition~\ref{gr:fields}
recovers $x_0$ from either type of optimal witness, and
Lemma~\ref{gr:fieldplane} covers the third case.

The polynomial $X^{3^\ell}-2$ is Eisenstein at two, so the
degree of $E_0$ is $3^\ell$. Every number field containing
$E_0$ has degree divisible by $3^\ell$. Conversely, the second
part of Proposition~\ref{gr:fields} gives an optimal ordinary
completion over a tower above $E_0$ with each step of degree
one or two. This is also an optimal deletion witness. Its
kernel gives a maximum plane over the same field.
\end{proof}

Even for $\ell=1$, coordinates obtainable from rational numbers
by real square roots and field operations cannot suffice. Any
finite list of such coordinates belongs to a common tower of
degree a power of two. More generally the lower bound on the
degree of a common number field grows as $2^{\Omega(\sqrt N)}$
along this family. This is a statement about a field containing
all coordinates together. It places no requirement that every
individual coordinate have high degree. The objects considered
here certify the matrix cost and the simultaneous linear
relations. The assertion does not impose a field of definition
on an arbitrary sequence of approximating tensor decompositions.

\section{An existential test for Euclidean limits}\label{me:section}

On the graph family a subset and a rank factorization give a short existential certificate. On arbitrary tensors one needs a certificate for a limit. We show directly why a universal quantifier over error tolerances can be removed even in the absence of bounds on the coefficients of a convergent decomposition.

\subsection{An infimum estimate}

Effective separation of semialgebraic sets is a standard tool in reductions to real feasibility. See Schaefer and \v Stefankovi\v c~\cite{meSS} for a separation bound, Jeronimo, Perrucci and Tsigaridas~\cite{meJPT} for bounds on minima on compact components, and \cite[Proposition~14.3]{meUnit} for the application to tensor limits. Here we use a determinant. Its dimension may be exponential. No entry of this determinant needs to be computed in the reduction.

Write $\|f\|_1$ for the sum of the absolute values of the coefficients of a polynomial $f$. The norm is submultiplicative, also when one of the indeterminates plays the role of a parameter.

\begin{lemma}\label{me:inf}
Let $p\in\mathbb Z[X_1,\ldots,X_h]$ be nonnegative on $\mathbb R^h$, with $h\ge1$, $\deg p\le D$ and $D\ge1$. Put
\[
 L=2D+2,\quad B=(L-1)^h,\quad M=h(L-2)+D,\quad
 H=(L+D+1)^M(1+\|p\|_1)^{M+1}.
\]
Then $\alpha=\inf_{\mathbb R^h}p$ is a zero of a nonzero integer polynomial of degree at most $B$ and coefficient norm at most
\[
 C=B!(2H)^B .
\]
In particular either $\alpha=0$ or $\alpha\ge 1/C$.
\end{lemma}

\begin{proof}
For $\epsilon>0$ minimize $p+\epsilon\sum_i X_i^L$ on $\mathbb R^h$. The function tends to infinity at infinity, so a minimizer $x(\epsilon)$ exists. For every fixed $y$,
\[
 \alpha\le p(x(\epsilon))
 \le p(y)+\epsilon\sum_i y_i^L .
\]
Taking the upper limit and then the infimum over $y$ gives $p(x(\epsilon))\to\alpha$. This step makes no compactness assertion about $x(\epsilon)$.

Let $\mathcal B$ consist of the $B$ monomials with each exponent at most $L-2$. For $m\in\mathcal B$, start with $mp$ and repeat the following operation $M$ times. In each term whose monomial contains $X_i^{L-1}$, taking the first such $i$, replace that factor by $-\partial_i p$. Multiply every term that was already in the box by $L\epsilon$. At the point $x(\epsilon)$ each round multiplies the value by $L\epsilon$, by the stationarity equations
\[
 L\epsilon x_i(\epsilon)^{L-1}=-\partial_i p(x(\epsilon)).
\]
Every branch still outside the box has dropped in total $X$-degree by at least one per round, starting from at most $M$. Thus after $M$ rounds only box monomials remain. The norm after a round is at most the old norm times $L+D\|p\|_1$. Each resulting row of coefficients in $\mathbb Z[\epsilon]$ has total norm at most $H$.

Call the matrix of rows $A(\epsilon)$, and write $v(x)$ for the column of box monomials evaluated at $x$. Then
\[
 A(\epsilon)v(x(\epsilon))
 =(L\epsilon)^M p(x(\epsilon))v(x(\epsilon)).
\]
There is a constant monomial, so this is an eigenvector relation. It does not require the monomials to be independent modulo the stationary equations. In particular we need no assumption on the number of stationary points. Consider
\[
 P(\epsilon,T)=\det\big((L\epsilon)^M T I_B-A(\epsilon)\big).
\]
The coefficient of $T^B$ is $(L\epsilon)^{MB}$, and the permutation expansion gives $\|P\|_1\le C$. Divide out the maximal common power of $\epsilon$ and set $\epsilon=0$. The result is a nonzero integer polynomial $P_0(T)$. Since $p(x(\epsilon))$ has a finite limit, continuity gives $P_0(\alpha)=0$.

If $0<\alpha\le1$, first divide out powers of $T$ in $P_0$. The remaining constant coefficient has absolute value at least one. The sum of all other terms at $\alpha$ has absolute value at most $C\alpha$. This proves the lower bound, which is automatic for $\alpha>1$.
\end{proof}

\subsection{How many squarings suffice?}

\begin{proposition}\label{me:image}
For a fixed degree bound, membership of a rational point in the Euclidean closure of the image of an explicitly listed rational polynomial map belongs to $\ER$.
\end{proposition}

\begin{proof}
Clear denominators in each output equation after subtracting the target. Take the sum $p$ of squares of these integer polynomials. Multiplying different coordinates by different nonzero constants preserves convergence to zero. The target is in the closure precisely when $\inf p=0$. We may add a dummy variable or increase $D$ to one. All variables are listed, and the bit lengths and number of terms after expansion are polynomial in the original description length.

Use the notation of Lemma~\ref{me:inf}. Compute the binary integer $B$ and an upper bound
\[
 U=B\big(\lceil\log_2(B+1)\rceil+2+\lceil\log_2(H+1)\rceil\big)
\]
on $\log_2 C$, using bit lengths if desired. Both $B$ and $H$ have polynomial bit length for fixed $D$. Choose $J$ equal to the bit length of $U$ plus one. Impose
\[
 2t_0=1,\qquad t_{j+1}=t_j^2\quad(0\le j<J),
 \qquad p(X)<t_J .
\]
This is an existential formula of polynomial size with $t_J=2^{-2^J}<1/C$. It is satisfiable precisely when the infimum is zero. In that case some finite point meets the strict inequality even when no point realizes the infimum.
\end{proof}

\begin{example}
The distinction between a zero and zero infimum is present for $p(u,v)=u^2+(uv-1)^2$. Setting $u$ small and $v=1/u$ makes the residual small. Conversely $p<\eta^2$ with $0<\eta<1$ forces $|v|>(1-\eta)/\eta$. A separate issue is the size of an attainable positive residual. For $k\ge1$ the polynomial
\[
 (2x_0-1)^2+\sum_{i=1}^k(x_i-x_{i-1}^2)^2+x_k^2
\]
has positive infimum, since any sequence driving the first $k+1$ terms to zero forces $x_k\to 2^{-2^k}$. Yet the infimum is at most $2^{-2^{k+1}}$. Thus a tolerance with just polynomially many binary places need not work even at degree four.
\end{example}

\begin{corollary}\label{me:tensor}
For each fixed order $d\ge2$, real ordinary border rank and real weighted symmetric border rank thresholds for explicit rational tensors belong to $\ER$. The same holds after any fixed grouping of the slots for ordinary border rank.
\end{corollary}
\begin{proof}
For ordinary rank take the sum of $r$ products with separate factor variables in each slot. For symmetric rank take the sum of $r$ powers with a real weight variable per term. These are polynomial maps of degrees at most $d+1$. For odd $d$ the weights can also be absorbed into the vectors. The dimension of the full tensor space bounds the necessary length in either case. Indeed the coordinate products span in the ordinary case, and a functional annihilating all symmetric powers gives a polynomial vanishing on every real vector and hence is zero on the symmetric space. Check symmetry first in the latter case. Capping the binary threshold at the dimension gives polynomial-size maps. Apply Proposition~\ref{me:image}, including for the arrays obtained by grouping.
\end{proof}

\section{From graph costs to the two tensor problems}\label{sy:section}

\begin{proof}[Proof of Theorem~\ref{in:graphthm}]
The polynomial in \eqref{in:graph} is $F_A$ because each edge contributes twice to $x^{\mathsf T}Ax$. Theorem~\ref{fo:main} at $c=0$ gives both identities. Corollary~\ref{gr:both} proves both completeness statements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{in:main}]
Take $A,N,K$ from Theorem~\ref{gr:main}. In the first reduction form $F_A$ and take threshold $N+2+K$. In a yes instance even symmetric border rank equals the threshold. In a no instance even ordinary border rank exceeds it. There are exactly
\[
 N+6|E|+3\le16N+3
\]
nonzero entries, where $E$ is the edge set of the output graph.

For the smooth reduction form $H_{A\oplus A}$ and take threshold $2N+3+2K$. Proposition~\ref{fo:smooth} proves the equivalence for either rank. The graph terms involve three distinct indices and the additional terms $z^3,w^3$ occupy new entries. There are at most $32N+5$ nonzero entries. Lemma~\ref{fo:modtwo} applies since $A\oplus A$ is integral with zero diagonal. One can also use $J_{A^{\oplus3}}$ with threshold $3N+2+3K$ by Proposition~\ref{fo:smoothplain}. This last variant has no nonzero entries with exactly two indices equal.

All three transformations take polynomial time in the dense encoding. Corollary~\ref{me:tensor} proves membership for the full languages. For a syntactic version of the smooth restriction, order the coordinates as in the construction, check that the indicated repeated adjacency blocks and fixed entries occur and that every other entry vanishes. This suffices to ensure smoothness and permits rejection of ill-formed strings in polynomial time.
\end{proof}

\subsection{Changing the price of deletion}

If $A$ has order $N$ and $\lambda_i$ are rational numbers at least one, let
\[
 b_\lambda(A)=\min_{S,D}
 \left(\sum_{i\notin S}\lambda_i+\operatorname{rank}(A_{SS}-D)\right).
\]
One can forbid deletion on a given subset by requiring those indices to be in $S$.

\begin{corollary}
The threshold problem for $b_\lambda$ is $\ER$-complete on the same graphs. This holds for every fixed rational price at least one, for individual prices included in the input, and with any specified subset protected from deletion.
\end{corollary}
\begin{proof}
Every optimum lies between $b_{\mathbb R}$ and $a_{\mathbb R}$. Thus the same instance and threshold work. In the formula of Corollary~\ref{gr:both} disjoin over a rank bound $l$ between zero and $N$ and require $\sum_i\lambda_i(1-s_i)+l\le K$, fixing protected indicators to one. Use factors of width $l$. Clearing denominators increases bit length polynomially.
\end{proof}

This does not identify a tensor interpretation of each price. The unit price in Proposition~\ref{fo:closure} is fixed by the geometry of escaping diagonals.

\subsection{An additive accuracy bound}

Let $D$ denote the side length of a symmetric array. The gap of one in Theorem~\ref{in:graphthm} can be amplified without a direct-sum theorem for general tensors.

\begin{theorem}\label{sy:add}
Fix $0<\delta\le1$ and $C>0$. A polynomial-time algorithm returning either real border rank to additive error at most $CD^{1-\delta}$ on the smooth binary cubic family would imply $\mathsf P=\ER$. The conclusion holds also on the family $F_G$ without a connectivity restriction.
\end{theorem}
\begin{proof}
Use $t$ copies of $A$ from the reduction in a single matrix with one pair $z,w$. On the smooth form the yes upper bound and no lower bound are respectively
\[
 tN+3+tK,\qquad tN+2+t(K+1).
\]
Here $D=tN+2$. Choose an integer $l>1/\delta$ and $t=c(N+2)^l$ for a sufficiently large fixed positive integer $c$. Then
\[
 \frac{t-1}{(tN+2)^{1-\delta}}
 \ \ge\ \frac{t^\delta}{2(N+2)^{1-\delta}}>2C.
\]
Comparing the estimate with the midpoint decides feasibility. The dimension remains polynomial and the support stays linear. For $F$ the gap is $t$ by the exact formula.
\end{proof}

Since the ranks here are bounded by twice the side length, a fully polynomial relative approximation scheme would also imply the same collapse, by asking for relative error $1/(8D)$. This argument alone gives no fixed multiplicative gap. Repetition multiplies the baseline rank along with the difference.

\subsection{A binary example separating the two fields}

We can keep the small discriminant calculation from Section~\ref{iv:section} visible after converting to a simple graph. This also gives a way to separate complex and real behavior on hard inputs.

\begin{proposition}\label{sy:gap}
There is a simple graph $B$ on $18$ vertices whose adjacency matrix $A_B$ satisfies
\[
 b_{\mathbb R}(A_B)=10,\qquad b_{\mathbb C}(A_B)=9.
\]
For $m$ copies of $A_B$ sharing $z,w$, the ordinary and symmetric Euclidean border ranks of $F$ are $28m+2$ over the reals and $27m+2$ over the complex numbers. For $H$ the real ranks exceed the corresponding complex ranks by at least $m-1$.
\end{proposition}

\begin{proof}
Take two triangles and join corresponding vertices by edges of weight $-2$. Theorem~\ref{iv:family} gives costs four and three. Equivalently changing the signs on one triangle by diagonal congruence turns the matching weight into $2$, preserving both costs. On each matching edge apply Lemma~\ref{gr:pair} twice with sign $+1$. This removes the edge and adds two disjoint pairs of adjacent vertices, each pair joined to both old endpoints. Leave the triangle edges unchanged. There are six applications and all final entries are zero or one.

The rank proof of Lemma~\ref{gr:pair} works over the complex numbers. In fact the elimination uses congruence and ordinary transpose, both the image condition and its failure are purely linear, and the rank-one block with the specified entry has the same forced coefficient. Thus both costs increase by six. Apply block additivity and Theorem~\ref{fo:main} with Corollary~\ref{fo:complex}. For $H$ use the real lower bound and add one cube to the complex upper bound with $c=1$.
\end{proof}

\begin{corollary}\label{sy:promise}
Real border rank thresholds remain $\ER$-hard on smooth symmetric binary cubic tensors even under the promise that the complex symmetric border rank is at most $97/100$ of the threshold.
\end{corollary}
\begin{proof}
To the two copies of $A$ in the smooth reduction append $m=20(N+1)$ copies of $A_B$, still sharing $z,w$. Use threshold
\[
 r=2N+3+2K+28m.
\]
By real block additivity and Proposition~\ref{fo:smooth} the decision is unchanged. For a complex upper bound use the trivial cost at most $N$ for each original block and the cost nine for each added block. The complex symmetric border rank is at most $4N+3+27m$. This is at most $0.97r$ because $0.16m>2.06N+0.09$ and $K\ge0$. The support stays linear and the modular smoothness proof is unchanged.
\end{proof}

The margin in Corollary~\ref{sy:promise} compares the fields on every output. It does not separate the two real answers by a constant factor. The real threshold still detects a difference of a single unit.

\section{Consecutive values, equality and individual bits}\label{bi:section}

The graph reduction has an additional property. A wrong answer to the scalar problem costs exactly one extra dimension, regardless of how many equations are violated. This is useful when combining several questions in a single tensor. The argument uses the particular choice of arithmetic primitives in \eqref{gr:inv}.

\begin{theorem}[Consecutive optima]\label{bi:one}
For the construction of Theorem~\ref{gr:main} on the original {\normalfont\scshape ETR-Inv} language let $\eta=0$ on feasible instances and $\eta=1$ otherwise. Then
\[
 a_{\mathbb R}(A)=b_{\mathbb R}(A)=K+\eta .
\]
Consequently both border ranks of $F_A$ are $N+2+K+\eta$.
\end{theorem}
\begin{proof}
All that remains to prove is an upper bound of $K+1$ without deletions on every input. Start with the four-dimensional table in Proposition~\ref{gr:table}. Assign every original variable the value one. Every unit and inverse equation holds. The two range tests hold on taking $t_x=1/\sqrt2$ and $u_x=1$. Every addition vector is now $(1,1,1,-1)$. Replace the fixed vector $d_3$ by $(1,1,-1,1)$. All addition tests now hold as well, since
\[
 1+1-1-1=0.
\]
The single failed prescription is the pairing of $d_3$ with $A_4$. It should be zero and is one. The other three coordinate prescriptions on $d_3$ are correct, and no storage, inverse or range test uses this index.

Let $P$ be the Gram matrix just obtained. In the coordinate space indexed by the table take $h$ with value one at $d_3$, minus one at $A_4$ and zero elsewhere. Then
\[
 P'=P+hh^{\mathsf T}
\]
repairs exactly that off-diagonal pair. The only other changes are diagonal. The vectors before correction have squared norm at most four, so all entries of $P'$ have absolute value at most five. We have a completion of rank at most five with entries in the required interval.

Retain the original five copies of every terminal. The forward construction in Proposition~\ref{gr:substitution} uses only the bounded entries and gives rank $4m+\operatorname{rank}P'$ by repetition and elimination. It never needs more copies to lift a rank-five matrix. The number of copies was used in the converse at rank four. Doubling the entries and applying Proposition~\ref{gr:compiler} adds $g_1+g_2$ to the optimum, giving the promised upper bound. Theorem~\ref{gr:main} supplies the lower bound in both cases.
\end{proof}

The extra equations in Section~\ref{gr:field} are unnecessary for this theorem. In particular the assignment of all ones would fail a test $x=2$. We use only the original complete language in the rest of this section.

\subsection{Exact equality}

Define $\mathrm D(\ER)$ to consist of differences $L_1\setminus L_2$ with $L_1,L_2\in\ER$. Define $\mathsf P^{\ER}_{\parallel}$ by polynomial-time computation making a polynomial number of nonadaptive queries to an $\ER$-complete language. We use these explicit definitions so that none of the statements require any separation of complexity classes. The use of maxima and parity follows the approach of Wagner~\cite{biW} for Boolean complexity classes.

\begin{theorem}\label{bi:diff}
For either real border rank, deciding equality to a specified integer is $\mathrm D(\ER)$-complete on symmetric binary cubic tensors. The same statement holds for each graph cost on simple graphs.
\end{theorem}
\begin{proof}
Equality to $r$ is the difference of the threshold languages at $r$ and $r-1$, treating a negative threshold as always false. For hardness take two queries, one for $L_1$ and one for $L_2$, and construct graphs with costs $K_i+\eta_i$ as in Theorem~\ref{bi:one}. Take two copies of the first and one of the second. The optimum on their disjoint union is
\[
 2K_1+K_2+2\eta_1+\eta_2.
\]
Both costs are additive because even after deletions all retained matrices are block diagonal. The last two terms sum to one exactly when the first query is true and the second false. This proves graph hardness. Take $F$ for the combined graph and add its order plus two to the target value. Theorem~\ref{in:graphthm} proves tensor hardness.
\end{proof}

\subsection{Computing a Boolean function of many answers}

The next lemma records precisely how a polynomial list of existential queries can be replaced by a list whose number of true answers encodes one decision bit.

\begin{lemma}\label{bi:parallel}
For every language in $\mathsf P^{\ER}_{\parallel}$ one can produce in polynomial time a nonempty list of existential sentences whose number of true members is odd precisely on the language.
\end{lemma}
\begin{proof}
On an input let the original queries be $\phi_1,\ldots,\phi_q$ and let $f$ be the Boolean output function of the answer vector for that input. The deterministic polynomial-time postprocessing can be written as a polynomial-size Boolean circuit by unrolling its computation. For a subset $S\subseteq[q]$ require $\phi_i$ for each $i\in S$, with all witnesses separate. Call such an $S$ admissible. Define
\[
 M=\max_{S\ \mathrm{admissible}}\big(2|S|+f(\mathbf1_S)\big).
\]
The unique admissible set of largest cardinality is the set of all true queries. Losing an element decreases the first term by at least two while the second can increase by at most one. Hence the parity of $M$ is the desired output.

For every $1\le j\le2q+1$ ask whether $M\ge j$. This is existential. Introduce Boolean real indicators $s_i$, impose each quantifier-free query body conditionally on $s_i=1$ and existentially quantify all witnesses. Encode the Boolean circuit with multiplication for conjunction and $1-x$ for negation, naming each gate by a variable. Require $2\sum_i s_i+f(s)\ge j$. There are exactly $M$ true queries on this new list, including the case $M=0$.
\end{proof}

\begin{theorem}\label{bi:parity}
For each of the two real border ranks the following are $\mathsf P^{\ER}_{\parallel}$-complete under polynomial-time many-one reductions.
\begin{enumerate}
\item Testing whether the rank is odd on symmetric binary cubic tensors.
\item Testing whether the bit of weight two of the rank is one on symmetric binary cubic tensors. Hardness holds even for the smooth family with all diagonal entries one.
\end{enumerate}
The parity of either graph cost on simple graphs is complete for the same class.
\end{theorem}

\begin{proof}
For membership ask all thresholds in parallel up to the dimension bound of Corollary~\ref{me:tensor}, or up to the order for graphs.

For hardness turn the list in Lemma~\ref{bi:parallel} into instances of {\normalfont\scshape ETR-Inv} by its many-one completeness. Form the disjoint union of the graphs of Theorem~\ref{bi:one}. If the list has length $q'$ and $M$ true answers, the two costs of this graph coincide at
\[
 b=\sum_i K_i+q'-M .
\]
Their parity differs from $M$ by a computable bit. To correct the graph parity one can add a single isolated edge, whose cost is one. For the tensor of the original union on $n$ vertices, the rank is $n+2+b$. Correct the known parity offset by adding an isolated vertex before forming $F$, if needed. It changes the order by one and the cost by zero.

For the smooth assertion use $H_{A\oplus A}$ where $A$ is the adjacency matrix of the union. Either rank is
\[
 2(n+1+b)+\varepsilon,\qquad \varepsilon\in\{0,1\},
\]
by Proposition~\ref{fo:smooth}. The bit of weight two is the parity of $n+1+b$, irrespective of $\varepsilon$. Again an isolated vertex before doubling corrects the known offset. In each case the constructed tensor has linear support.
\end{proof}

This use of one bit differs from the two consecutive values in Theorem~\ref{bi:one}. There one knows a baseline in advance and asks a single feasibility question. Here the baseline is shared by a list of questions, and the parity computation can express an arbitrary polynomial-time Boolean combination of their answers. Neither result requires an efficient algorithm to recover an optimal decomposition.

\subsection{Comparing two smooth forms of equal dimension}

Parity is sensitive to the order of the input because an isolated vertex shifts the tensor rank. We can instead insist on identical dimensions on both sides and ask a strict comparison question. This also allows the two ranks on the two sides to be chosen differently.

\begin{theorem}\label{bi:compare}
Choose $R_1$ and $R_2$ independently from real ordinary and real symmetric border rank. The language
\[
 R_1(T_1)<R_2(T_2)
\]
on pairs of symmetric binary cubics of equal side length is $\mathsf P^{\ER}_{\parallel}$-complete. The reduction produces smooth forms with all diagonal entries one and linear support. It works with the same answer for all four choices of $R_1,R_2$.
\end{theorem}

\begin{proof}
Parallel threshold queries for both ranks give membership. For hardness keep the list in the proof of Lemma~\ref{bi:parallel} in increasing order of $j$. Thus its length is $2q+1$ and its true answers occupy the first $M$ positions. Use Theorem~\ref{bi:one} at each position. Take one disjoint union of the odd positions and another of the even positions. Their costs before adjustment are
\[
 b_o=B_o-\lceil M/2\rceil,\qquad b_e=B_e-\lfloor M/2\rfloor,
 \qquad B_a=\sum_{j\text{ in group }a}(K_j+1).
\]
These identities also hold if one group is empty, using the empty sum. Make both baselines equal to $\max(B_o,B_e)$ by adding disjoint single edges to the lower side. Their number is polynomial since $K_j$ is bounded by the order of its graph. Equalize the orders by adding isolated vertices, and if needed add one more isolated vertex to both graphs to ensure positive order. Write $n$ for the resulting common order and $b'_o,b'_e$ for the resulting costs. Then
\[
 b'_e-b'_o=\begin{cases}
 0&\text{if } M\text{ is even},\\
 1&\text{if } M\text{ is odd}.
 \end{cases}
\]
The difference zero alone is insufficient in the smooth case, because the two ranks may be at different ends of their one-unit intervals.

Take four copies of each adjusted graph. Adjoin one isolated edge to the odd side and two isolated vertices to the even side. Now both orders equal $4n+2$ and the new costs are
\[
 c_o=4b'_o+1,\qquad c_e=4b'_e .
\]
Write $A_o,A_e$ for the final adjacency matrices. Set $T_1=H_{A_o}$ and $T_2=H_{A_e}$. The possible values of $R_2(T_2)-R_1(T_1)$ lie in
\[
 [c_e-c_o-1,\ c_e-c_o+1].
\]
For even $M$ this is $[-2,0]$, and for odd $M$ it is $[2,4]$. This proves the equivalence and removes any dependence on a choice of endpoint. Every step preserves a linear edge bound. Lemma~\ref{fo:modtwo} proves smoothness.
\end{proof}

\begin{corollary}
The comparison in Theorem~\ref{bi:compare} remains hard with the additional promise that the two ranks are distinct, whichever of the two interpretations of rank is used on either side.
\end{corollary}
\begin{proof}
Use six copies instead of four and adjoin two isolated edges on the odd side and four isolated vertices on the even side. The two possible differences of graph costs become $-2$ and $4$, so even after the uncertainty of one unit the signs are strict.
\end{proof}

For instance if $M=3$, the true positions in the odd list are $1,3$ and the only true position in the even list is $2$. Equalizing the known baselines leaves the odd cost one below the even cost. If the next query also becomes true, the costs tie. The asymmetric final adjustment converts precisely this tie to a negative answer. The comparison uses no estimate for the absolute rank of a smooth form beyond the one-unit interval.

\section{An exact formula in odd order}\label{od:section}

A higher-order lift must perform two tasks. It must give enough independent rows after grouping to charge for the vertex variables, and it must allow arbitrary diagonal corrections over the reals. A positive definite moment matrix does both. The starting point is the construction of \cite[Section~10.1, Lemma~10.2 and Proposition~10.3]{foFinite}. We include the details because the extra column and the exact treatment of limits are important here.

\subsection{The form and the three ranks}

Let $d=2s+1$ with $s\ge1$. Fix real numbers $\mu_0,\ldots,\mu_{2s-2}$ such that $\mu_0=1$ and
\[
 H=(\mu_{i+j})_{0\le i,j<s}
\]
is positive definite. In this section $H$ without a subscript denotes the moment matrix. For $Q$ a real symmetric $n$ by $n$ matrix and $c$ real, define
\begin{align}
 P_{Q,c}={}&\sum_{i=1}^n\sum_{j=0}^{2s-2}
 \binom dj\mu_j x_i^{d-j}z^j \notag\\
 &+\binom d2 z^{d-2}x^{\mathsf T}Qx+d z^{d-1}w+cz^d .
 \label{od:form}
\end{align}
As in order three, set each ordered entry equal to the monomial coefficient divided by the number of distinct orders. When $s=1$ this is just $F_Q+cz^3$.

Let $\underline R_{1,s,s}$ be ordinary real border rank after grouping the slots into three ordered lists of lengths $1,s,s$. The resulting three factors may be completely arbitrary in the grouped spaces. Since a product remains a product after grouping, we have
\begin{equation}\label{od:chain}
 \underline R_{1,s,s}\le\underline R\le\underline R_{\mathrm{sym}} .
\end{equation}

\begin{theorem}\label{od:exact}
For every choice of the positive definite data above,
\[
 \underline R_{1,s,s}(P_{Q,c})
 =\underline R(P_{Q,c})=\underline R_{\mathrm{sym}}(P_{Q,c})
 =ns+2+b_{\mathbb R}(Q).
\]
The same lower bound holds if an arbitrary multiple of $w^d$ is added. The upper bound then increases by at most one.
\end{theorem}

The last assertion is relative to the stated formula for $P_{Q,c}$. Nothing in the proof requires that two of the grouped factors in a decomposition be equal.

\subsection{Supplying the last moment}

The next elementary fact is a finite form of the spectral argument behind Gaussian quadrature, as in Golub and Welsch~\cite{odGW}. We need a free last moment rather than a preassigned measure.

\begin{lemma}\label{od:moment}
For every $\tau\in\mathbb R$ one can set $\mu_{2s-1}=\tau$ and write
\[
 \mu_j=\sum_{\nu=1}^s\lambda_\nu t_\nu^j
 \quad(0\le j\le 2s-1)
\]
with real $t_\nu$ and nonnegative $\lambda_\nu$.
\end{lemma}
\begin{proof}
Make the polynomials of degree less than $s$ into a real inner product space using $H$ in the monomial basis. Define a linear operator $B$ by
\[
 \langle X^i,BX^j\rangle=\mu_{i+j+1}\qquad(0\le i,j<s).
\]
It exists uniquely by nonsingularity and is self-adjoint. For $0\le j<s-1$ it sends $X^j$ to $X^{j+1}$ by pairing against the whole basis. Therefore $B^j1=X^j$ for $j<s$. For $k\le2s-2$ write $k=i+j$ with $0\le i,j<s$. Then
\[
 \langle 1,B^k1\rangle=\langle X^i,X^j\rangle=\mu_k.
\]
For $k=2s-1$ compute $\langle X^{s-1},BX^{s-1}\rangle$ instead. Take an orthonormal eigenbasis and use its eigenvalues and the squared coordinates of $1$ in that basis. This includes $s=1$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{od:exact}]
First fix a diagonal $D$ with $\operatorname{rank}(Q-D)=b$. For each $i$ apply Lemma~\ref{od:moment} with $\tau=D_{ii}$ and subtract from $P_{Q,c}$ the $s$ weighted powers
\[
 \sum_{\nu=1}^s\lambda_{i\nu}(x_i+t_{i\nu}z)^d .
\]
These remove all the prescribed moments. Since $2s-1=d-2$, the next term removed is exactly $\binom d2 D_{ii}x_i^2z^{d-2}$. The remaining two terms of each expansion can affect only $z^{d-1}x_i$ and $z^d$. Consequently the remainder after all $ns$ powers has the form
\[
 \binom d2 z^{d-2}x^{\mathsf T}(Q-D)x+
 d z^{d-1}L+c'z^d
\]
with $L$ a real linear form and $c'$ a scalar. Lemma~\ref{fo:jet} supplies length $b+2$ in the limit. All weights are absorbed since $d$ is odd.

Now let $b=b_{\mathbb R}(Q)$. By Proposition~\ref{fo:closure} there are symmetric matrices $Q_j\to Q$ and diagonals $D_j$ with $\operatorname{rank}(Q_j-D_j)\le b$, by restoring the diagonal of $Q$ in that proposition. The construction applies to each $Q_j$. The forms depend continuously on $Q_j$, so closedness gives the same bound for $Q$. One more power suffices for any multiple of $w^d$.
\end{proof}

\subsection{The rectangular pencil after grouping}

The grouped spaces are large. We need only $ns+1$ rows and $ns+2$ columns. We specify individual ordered words, to avoid introducing multinomial factors. For $i\in[n]$ and $0\le j<s$, use the length-$s$ word
\[
 W_{ij}=x_i^{s-j}z^j
\]
in that order. Keep these words on both sides, followed by $z^s$ on both sides and one further column $z^{s-1}w$. Use $(y,t,u)$ for the coordinates of the first contraction corresponding to $(x,z,w)$. Write $m=ns$.

Denote the top left $m$ by $m$ block by $M_0$ and the last row on its left by $r_0$. The two final columns are written as $N_0$ above and $v_0$ below. At $t=0$ the first blocks are
\begin{align}
 M_0(y,0,u)&=\operatorname{diag}(y)\otimes H,\label{od:block}\\
 r_0(y,0,u)_i&=y_i f^{\mathsf T}+(Qy)_i e^{\mathsf T},\label{od:row}
\end{align}
where the subscript $i$ denotes a block of $s$ consecutive entries, $e$ is the last standard vector in $\mathbb R^s$, and
\[
 f_j=\mu_{s+j}\ (0\le j<s-1),\qquad f_{s-1}=0 .
\]
Indeed a retained word has at least one $x$ letter. With the contracting letter also an $x$ the top block sees at least three such letters, so only a single vertex can occur there. In the bottom row the last word of each block has just one $x$ letter. It sees exactly the quadratic term, including the diagonal entries of $Q$. All other words in that row see the moment with index $s+j$. A contracting $w$ contributes to neither left block.

At arbitrary $t$ the final two columns satisfy
\[
 N_0=\big(r_0^{\mathsf T}\ \ 0\big),\qquad
 v_0=(u+ct,\ t).
\]
Symmetry gives the transpose column. The column containing $w$ vanishes on top because there is at least one $x$ in every top row. The entries in the last row follow from $dz^{d-1}w+cz^d$. No selected row contains $w$, so a supplementary $w^d$ makes no change.

\begin{proof}[Lower bound in Theorem~\ref{od:exact}]
Right multiply the leading columns by $I_n\otimes H^{-1}$. Denote the resulting leading block by $M$ and bottom left row by $\widetilde r$. At $a_0=(\mathbf1,0,0)$ the leading block is the identity. Subtract $h=\widetilde r(a_0)$ times the top rows from the bottom row. The normalized blocks are now
\[
 M,\qquad N=N_0,\qquad r=\widetilde r-hM,\qquad v=v_0-hN_0.
\]
These are fixed operations on grouped factors. Suppose the restricted pencil has ordinary border rank $m+k$. Lemma~\ref{fo:common} gives a subspace $L$ of dimension at least $n+2-k$ satisfying
\[
 v(a)=r(a)N(a_0),\qquad r(a)M(b)=r(b)M(a)
 \quad(a,b\in L).
\]
The second column in the first identity gives $t=0$. At $t=0$ the first column determines $u$ uniquely from $y$, by \eqref{od:block} and \eqref{od:row}. Projection of $L$ to the $y$ coordinates is therefore injective.

On $L$ the block $M$ is $\operatorname{diag}(y)\otimes I_s$. In block $i$ the row $r$ reduces to
\[
 \big((Qy)_i-(Q\mathbf1)_iy_i\big)e^{\mathsf T}H^{-1}.
\]
The $f$ terms cancel. Since $e^{\mathsf T}H^{-1}\ne0$, the second identity gives
\[
 (Qy)_i y'_i=(Qy')_i y_i
\]
on the projected subspace. Lemma~\ref{fo:plane} bounds its dimension by $n-b_{\mathbb R}(Q)$. Hence $k\ge2+b_{\mathbb R}(Q)$. Selection of rows and columns cannot increase grouped border rank, so \eqref{od:chain} and the upper bound prove the theorem.
\end{proof}

\subsection{Alphabets and smoothness}

\begin{theorem}\label{od:hard}
Fix an odd order $d=2s+1\ge3$. For each of the three ranks in \eqref{od:chain}, the threshold problem is $\ER$-complete on symmetric arrays over a finite alphabet of nonnegative integers depending only on $d$. For $d=3,5$ the alphabet is $\{0,1\}$. Hardness holds with linear support, all diagonal entries one and smooth projective hypersurface over $\mathbb C$.
\end{theorem}

\begin{proof}
Use $\mu_0=1$ and zero odd moments. For $s=1$ this finishes the choice. For $s=2$ take $\mu_2=1$, giving $H=I_2$. For $s\ge3$ choose $\mu_{2j}$ successively for $1\le j<s$ as positive even integers large enough for positive definiteness of the leading block of order $j+1$. All other entries in that block have already been fixed. Its Schur complement in the last position is the chosen integer minus a fixed real number, proving that the recursion succeeds.

Take the graph matrix $A$ of Theorem~\ref{gr:main}, and form
\[
 P_{A\oplus A,1}+w^d .
\]
The moment terms have at least three copies of a single vertex. The graph term has two different vertices, each occurring once. For an edge the collected coefficient $2\binom d2$ is exactly the number of orders of those letters among $d-2$ copies of $z$. The term containing a single $w$ has $d$ orders. Thus the array entries belong to $\{0,1,\mu_0,\ldots,\mu_{2s-2}\}$ and the diagonal is all ones. The number of ordered entries per vertex and per edge is bounded in terms of $d$ alone.

Modulo two the polynomial reduces to
\[
 \sum_i x_i^d+z^d+w^d+z^{d-1}w .
\]
Indeed the graph coefficients are even and the only positive mixed moment needing inspection outside the even construction is $\binom52=10$. Since $d$ is odd the partial derivatives of the reduction are
\[
 x_i^{d-1},\qquad z^{d-1},\qquad w^{d-1}+z^{d-1}.
\]
They span the individual $(d-1)$st powers. In $p$ variables all monomials of degree $p(d-2)+1$ are divisible by one of those powers. As in Lemma~\ref{fo:modtwo}, the products of the integral derivatives by monomials of the complementary degree have a full-rank minor modulo two, hence over $\mathbb C$. There is no common projective zero of the derivatives.

For an input graph of order $N$ use threshold $2Ns+3+2K$. By Theorem~\ref{od:exact} the yes upper bound equals the threshold and the no lower bound exceeds it. The output dimension and description length are polynomial for fixed $d$. Corollary~\ref{me:tensor} proves membership.
\end{proof}

\begin{example}[Order five]
With the binary choice the unmodified form at $c=0$ is
\[
 \sum_{i=1}^n(x_i^5+10x_i^3z^2)
 +20z^3\sum_{\{i,j\}\in E}x_ix_j+5z^4w .
\]
The three ranks are $2n+2+b_{\mathbb R}(A)$. In the moment construction the matrix of the operator $B$ in the orthonormal basis $1,X$ is
\[
 \begin{pmatrix}0&1\\1&\tau\end{pmatrix}.
\]
Its eigenvalues are always real and distinct, even for negative $\tau$. In the grouped lower bound the selected words are $x_i x_i,x_i z$ for each $i$, followed by $zz$ and the extra column $zw$. This gives an explicit instance of the two roles of the moment data.
\end{example}

\begin{remark}
For $s\ge3$ a positive definite matrix of the indicated Hankel form with binary entries is impossible. Its first and third diagonal entries must both be one, and their mutual entry is $\mu_2$, which must also be one as the second diagonal entry. The corresponding principal minor vanishes. This explains why the positive definite construction changes alphabet beyond order five. It does not preclude other binary constructions.
\end{remark}

\section{Relation to prior work and scope}\label{li:scope}

\subsection{Which rank and which closure?}

H{\aa}stad's theorem on tensor rank \cite{litHa} and the broader complexity results of Hillar and Lim \cite{litHL} concern a number of computationally hard questions about tensors. Exact rank over the reals has a direct interpretation in terms of existential algebra. The universality results of Schaefer and \v Stefankovi\v c \cite{litSS} and Shitov \cite{litSh} explain how algebraic feasibility enters exact rank. For the place of these problems in real complexity theory see the compendium \cite{litSCM}.

There are two independent changes when moving from such problems to this paper. First, low-rank decompositions need not form a closed set. De Silva and Lim \cite{litDL} give a systematic treatment of the resulting approximation problem. Example~\ref{fo:zero} displays its effect within the present family at every dimension. A reduction based on reading coordinates of an exact decomposition must survive the loss of those coordinates in a limit. Our lower bound retains a plane in a fixed finite-dimensional space. It uses compactness of the space of planes even when no summand in a decomposition is bounded.

Second, the real and complex questions are different even for arrays with small integer entries. Banchi \cite{litBa} studies real ternary cubics, and Seigal and Sturmfels \cite{litSe} describe real rank-two geometry. Our dimension is unbounded, and our real inputs can lie well inside a complex rank threshold on both answers to the decision problem. Proposition~\ref{sy:gap} measures this using a fixed graph. Corollary~\ref{sy:promise} separates the threshold used in a real reduction from a complex upper bound on every instance.

The symmetric restriction is another independent issue. Comon, Golub, Lim and Mourrain \cite{litCo} develop symmetric tensor rank. Shitov's counterexample \cite{litCom} concerns exact rank. It does not answer the border-rank comparison here. Seigal \cite{foSeigal} proves equality results in small dimensions and at small ranks. For our forms an ordinary lower bound and a symmetric upper bound meet. We never average a decomposition over the permutation group. Such averaging could increase its length. The smooth modifications require a threshold comparison only, and we leave equality of the two ranks on the full smooth family undecided.

\subsection{The closest reductions}

The following distinctions are particularly important for interpreting the completeness result.

\begin{itemize}[leftmargin=1.5em]
\item Complex border-rank hardness for three-way arrays and constant-factor versions appear in \cite{litG,foGanz}. The common-subspace method used here belongs to that line of work. A related formulation in terms of quotient spaces and change of domain appears in \cite{litDom}. Lemma~\ref{fo:common} includes simultaneous constraints from the extra columns. These recover the contribution of both distinguished coordinates.
\item Real Euclidean border-rank completeness is already known in the three-way setting of \cite[Corollary~14.4]{meUnit}, including the restriction of equality between two factors. Requiring a third equal factor changes the admissible decompositions. In addition the input itself here is invariant under all six permutations and has only zeros and ones.
\item The smooth symmetric gap theorem \cite[Theorem~10.1]{foFinite} already gives NP-hardness on sparse smooth symmetric binary cubics, with a real symmetric upper bound and a complex ordinary lower bound. In particular smoothness, sparsity and binary entries by themselves are prior features. Its multiplicative guarantee is stronger than a one-unit gap for approximation. The present threshold result uses arbitrary bounded real feasibility and gives consecutive values on the family with $w$. The distinction is the source decision problem and the precision with which the integer answer is controlled.
\end{itemize}

The cost in \eqref{fo:budget}, the idea of a moment lift and the smoothness test modulo two occur in \cite[Section~10.1]{foFinite}. For the comparison in degree three, dropping $w$ leaves two possible units of uncertainty in Proposition~\ref{fo:smoothplain}. Keeping $w$ but dropping its row in one factor of the pencil supplies an additional equation. This makes the formula exact before $w^3$ is added. Closing the projected diagonal problem also permits the upper bound to use the same deletion cost as the lower bound. These two changes make it possible to count independent feasibility answers by one rank.

\subsection{The distinction between three matrix problems}

In the graph minimum-rank problem surveyed by Fallat and Hogben \cite{litFH}, the graph typically specifies the off-diagonal zero pattern. On an edge one may choose a nonzero value. Here every edge is prescribed to have value one. This distinction matters even before converting a matrix to a graph. The off-diagonal patterns of the two six-row examples in Proposition~\ref{iv:open} coincide, yet their real costs differ.

A second problem asks for a positive semidefinite completion or a decomposition into a diagonal plus a positive semidefinite matrix. The identification question in factor analysis and the six-variable phenomenon are relevant precedents \cite{litBe}. Tun\c{c}el, Vavasis and Xu \cite{gr:TVX} analyze the complexity of diagonal decomposition with positivity requirements. Our final completions may be indefinite. Positivity is forced only in the recovered rank-four table, through the three lists of anchors. The interval construction deliberately uses unrestricted symmetric matrices, and the proof works when the internal block is singular.

A third setting allows arbitrary missing entries. The geometry of typical ranks over the reals and generic ranks over the complex numbers is developed in \cite{ivBBS,ivBBL}. Chawin and Haviv \cite{litCH} study hardness results for low-rank matrix completion, including approximation of prescribed entries. In our construction the arbitrary missing entries exist at an intermediate stage only. The entire off-diagonal part is fixed before the tensor is formed. The continuum in Lemma~\ref{iv:interval} and the singular-block calculation in Lemma~\ref{gr:elim} are what permit this change. A construction offering only a finite list of corrections at each missing pair would not directly lift the bounded Gram witnesses of Proposition~\ref{gr:table}.

\subsection{Questions left by the formulas}

Three quantitative questions remain. First, does $H_Q$ always choose one particular endpoint of \eqref{fo:hbound} under additional graph hypotheses? A formula would remove the doubling used to read the graph optimum on smooth inputs. Second, can a binary lift in every odd order retain the real upper bound and exact cost formula? The obstruction at the end of Section~\ref{od:section} applies to one positive definite moment construction. Third, can a reduction from real feasibility separate the two \emph{real} answers by a fixed multiplicative factor? The additive amplification in Theorem~\ref{sy:add} and the field comparison in Corollary~\ref{sy:promise} each control a different quantity. Neither gives such a separation.

\end{document}